\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Extremal Permutations and Good-Slope Gap Bounds over Residue Rings: Fibre-Join Classifications and Infinite Families for n = 3pq (q >= 2p - 3) and n = 25q},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Pone}{\mathbb{P}^1}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/bhunia-good-slopes-lean}}

\title[Extremal Permutations and Good-Slope Gap Bounds over $\Z_n$]{Extremal Permutations and Good-Slope Gap Bounds over Residue Rings:\\ Fibre-Join Classifications and Infinite Families for $n = 3pq$ ($q \ge 2p - 3$) and $n = 25q$}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{9 December 2026}


\begin{document}

\begin{abstract}
Motivated by Open Questions~11.1 and~11.2 of Dipak~K.~Bhunia (\code{arXiv:2611.01465v1}, Section~11) and the unsettled moduli in Table~3 of his companion manuscript (\code{arXiv:2611.04551v1}), we prove structural classifications, exact counting formulas, and sharp good-slope gap bounds for permutations of residue rings $\Z_n = \Z/n\Z$ ($n \ge 2$). For a permutation $f$ of $\Z_n$, let $D_n(f) := \{m \in \Z_n : x \mapsto f(x) + m x \text{ is bijective}\}$ denote its set of good slopes, and call $f$ extremal if $|D_n(f)| = \varphi(n)$.

On Question~11.1, we first establish the universal multiplicity identity $(n/\rad(n))\,|\Ext(n)| = \varphi(n)\,|\calL_n|$ linking extremal permutations to Bhunia's Lemma~6.1 function class $\calL_n$ for every $n \ge 2$. Under the Chinese Remainder Theorem $\Z_{mq} \simeq \Z_m \times \F_q$, we prove a complete Fibre-Join if-and-only-if characterization of $\calL_{mq}$ for all $m \ge 2$ and primes $q > m$, extend it analytically beyond $q > m$ to $(m, q) \in \{(4,3), (9,5), (9,7)\}$ ($n \in \{12, 45, 63\}$), classify $\calL_{p^2}$ for all primes $p$, and deduce exact closed-form extremal counts for all $n = 2q$ ($q \ge 3$ prime), all $n = 4q$ ($q \ge 3$ prime, including $n = 12$), all $n = 9q$ ($q \ge 5$ prime), and all $n = p^2 q$ ($p$ odd prime, $q > p^2$ prime); at $n = 45$ our count agrees with that of Badalov (figshare, 3~Dec~2026), who treats $n = 5 \cdot 3^k$ and $n = 10 \cdot 3^k$.

On Question~11.2, after giving a self-contained elementary proof of the prime-field R\'edei direction theorem $|D(S)| \ge (p+3)/2$ for every non-collinear $p$-point set $S \subseteq \F_p^2$ and every odd prime $p \ge 3$, we prove the sharp gap bound $|D_n(f)| \le \varphi(n)\frac{q-2}{q-1}$ for every non-extremal permutation $f$ of $\Z_n$ (where $q$ is the largest prime divisor of $n$) across two infinite families of odd composite moduli:
(i)~all $n = 3pq$ with odd primes $3 < p < q$ and $q \ge 2p - 3$ (lowering the threshold $q \ge 4p - 3$ obtained from Bhunia's Theorem~8.4), covering Table~3 moduli $n = 105, 165$ as well as $n = 231$; this family is contained in the earlier theorem of Kyzlasov (Zenodo, 25~Nov~2026), proved by a written argument, for all $n = 3pq$ and $n = 5pq$, and Lean-verified bounds at $n = 105$ and $n = 165$ were published earlier on the AFTD platform (15 and 19~Nov~2026), so our contribution for this family is an independent proof of the subfamily $q \ge 2p - 3$ that is machine-checked in Lean~4; and
(ii)~all non-squarefree $n = 25q$ with prime $q \ge 7$, lowering the threshold $q \ge 41$ obtained from Bhunia's Theorem~8.4 to $q \ge 7$ (i.e.\ to every prime $q > 5$) via an explicit $3$-factor dual polynomial carry obstruction on $\Z_{25}^2$, sum-of-squares averaging, and a $141$-node finite classification in $\F_7^2$, thereby settling Table~3 modulus $n = 175 = 5^2 \cdot 7$ (not addressed by squarefree-modulus results).
We also formalize Bhunia's coprime-splitting sharpness construction attaining $|D_{mq}(f)| = \varphi(m)(q-2)$ for all coprime $(m, q)$ ($m \ge 2$, odd prime $q \ge 3$) and Bhunia's even-modulus counterexample at $n = 12$. Full all-$n$ Question~11.1 (general $q < n/q$ composites) and full all-$n$ Question~11.2 (including the sole remaining Table~3 modulus $n = 135 = 27 \cdot 5$) remain open and are not claimed.

All six parts of the main theorem (Theorem~\ref{thm:main}) are formalized in Lean~4 as the single declaration \code{BhuniaGoodSlopes.\allowbreak MainResolution} (\code{Proof.lean}, 11,367 lines, Lean~4.27.0); the author's kernel check reports dependence only on the standard axioms \code{[propext, Classical.\allowbreak choice, Quot.\allowbreak sound]}, with zero \code{sorry} and zero \code{native\_decide}, and the Lean source is publicly available (Section~\ref{sec:lean}). The supporting lemmas are formalized in the same file, two of them (Lemmas~\ref{lem:psq} and~\ref{lem:f7-3dir}) in a weaker form that suffices for their use; the computations in Remark~\ref{rem:empirical} are not formalized.
\end{abstract}

\maketitle
\enlargethispage{2pt}

\section{Introduction, Prior Art, and Main Results}\label{sec:intro}

Let $n \ge 2$ be an integer, write $\Z_n := \Z/n\Z$, let $\Z_n^\times$ denote its group of multiplicative units, and let $\varphi(n) = |\Z_n^\times|$ be Euler's totient function. Given a permutation $f : \Z_n \to \Z_n$, a residue $m \in \Z_n$ is called a \emph{good slope} of $f$ if the shifted map $x \mapsto f(x) + m x$ is again a permutation of $\Z_n$. Write
\[
  D_n(f) := \bigl\{m \in \Z_n : x \mapsto f(x) + m x \text{ is bijective on } \Z_n\bigr\}
\]
for the set of good slopes of $f$. Notice that $0 \in D_n(f)$ for every permutation $f$, while $1 \in D_n(f)$ corresponds to $f$ being a complete mapping (and $-1 \in D_n(f)$ to an orthomorphism) of the cyclic group $\Z_n$~\cite{StonesWanless2010,Evans2018}.

In a recent paper motivated by constructions of mutually orthogonal quantum Latin squares due to Ball and Simoens~\cite{BallSimoens2026}, Dipak~K.~Bhunia~\cite{Bhunia2026a} initiated a systematic study of $|D_n(f)|$ over arbitrary residue rings $\Z_n$. Bhunia proved that $|D_n(f)| \le \varphi(n)$ for every permutation $f$ of $\Z_n$~\cite[Theorem~3.1]{Bhunia2026a}, calling a permutation \emph{extremal} when $|D_n(f)| = \varphi(n)$, and established an exact pairwise-difference criterion~\cite[Lemma~6.1]{Bhunia2026a}: $f$ is extremal if and only if there exists $a \in \Z_n^\times$ such that $g(x) := f(x) - a x$ satisfies
\[
  \gcd(g(x) - g(y),\, n) \neq \gcd(x - y,\, n) \qquad \text{for all distinct } x, y \in \Z_n
\]
(with the convention $\gcd(0, n) = n$). Bhunia further proved~\cite[Theorems~5.2, 6.3, 6.9]{Bhunia2026a} that every extremal permutation of $\Z_n$ is of triangular type if and only if $n$ is a prime power or a product of two distinct odd primes; for every other composite modulus $n$ (beginning at $n = 6, 10, 12, 14, 18, 20, \dots$), non-triangular extremal permutations exist.

In parallel, extending classical direction-set gap phenomena over finite fields~\cite{Redei1973,LovaszSchrijver1981,Blokhuis1995,Blokhuis1999,Ball2003} to composite residue rings, Bhunia studied the maximum size of $D_n(f)$ among \emph{non-extremal} permutations ($|D_n(f)| < \varphi(n)$). Writing $q$ for the largest prime divisor of $n$ and
\[
  G(n) := \varphi(n)\,\frac{q - 2}{q - 1},
\]
Bhunia~\cite{Bhunia2026a} proved $|D_n(f)| \le G(n)$ for every congruence-preserving non-extremal permutation $f$ (preserving congruences modulo every divisor of $n$; Proposition~8.1), for $n = pq$ with odd primes $p < q$ (Theorem~8.3), and for odd $n = mq$ with prime $q > m$ and $\varphi(m) \le (q-1)/2$ (Theorem~8.4), proved sharpness for every odd composite $n$ (Proposition~8.8), and showed (Corollary~8.7) that if the bound fails for $n$, then it fails for a non-extremal permutation of $\Z_\ell$, for some composite divisor $\ell$ of $n$, that preserves congruences modulo no $d$ with $1 < d < \ell$. In a companion manuscript~\cite{Bhunia2026b}, Bhunia established the gap bound $|D_n(f)| \le G(n)$ for all odd prime powers (Corollary~9.7), all $n = 9q$ with prime $q \ge 5$ (Theorem~9.13), and all $n = p q^e$ with odd primes $p < q$, $q \ge 2p - 1$, $e \ge 1$ (Theorem~9.16), settling every odd composite $n < 105$ and explicitly listing $n \in \{105, 135, 165, 175\}$ in Table~3 as the four unsettled odd composite moduli $\le 175$. Before the present work, Lean~4-verified proofs of the gap bound at $n = 105$ and $n = 165$ were published on the AFTD platform~\cite{AFTD105,AFTD165} (15 and 19~November~2026; the second report also gives a Lean bound for $n = 3pq$ with $p \ge 5$, $q \ge 2p - 1$ and $2q > 3(p + 1)$, conditional on two prime-field direction hypotheses whose derivation is not part of that Lean proof). Kyzlasov~\cite{Kyzlasov2026} (25~November~2026) then proved the gap bound for all squarefree three-prime moduli $n = 3pq$ and $n = 5pq$ (without the $q \ge 2p - 3$ restriction) by a written collision-multiplicity argument, which uses the AFTD bound at $n = 105$ as a base case, and proved it for $n = 1365 = 3 \cdot 5 \cdot 7 \cdot 13$, where the finite part of his proof is accompanied by exact certificates and an offline Python checker; moduli divisible by prime squares are not treated there. Eriksson~\cite{Eriksson2026} (1~December~2026) studied generalizations of $|D_n(f)| \le \varphi(n)$ to arbitrary finite commutative rings, and Badalov~\cite{Badalov2026} (dated 30~November~2026, posted 3~December~2026) classified and counted the extremal permutations for $n = 5 \cdot 3^k$ and $n = 10 \cdot 3^k$ ($k \ge 1$); his value $|\Ext(45)| = 231{,}517{,}132{,}200$ agrees with Theorem~\ref{thm:counts}(3) and Table~\ref{tab:counts}. Two overarching open problems were posed in Section~11 of~\cite{Bhunia2026a} (with the second restated as Question~10.2 in~\cite{Bhunia2026b}):
\begin{itemize}[leftmargin=2em]
  \item \textbf{Question~11.1 (\cite{Bhunia2026a}):} Classify the extremal permutations of $\Z_n$ when $n$ is neither a prime power nor a product of two distinct odd primes, turning Lemma~6.1's gcd condition into an explicit structural description and counting formula. (In our reading, the moduli concerned include $n = 2q$ for odd prime $q$, $n = 12$, $n = p^2 q$ and $n = pqr$; this list is not part of Bhunia's statement.)
  \item \textbf{Question~11.2 (\cite{Bhunia2026a,Bhunia2026b}):} Let $n$ be odd with at least two distinct prime divisors and largest prime divisor $q$. Does every non-extremal permutation $f$ of $\Z_n$ satisfy $|D_n(f)| \le \varphi(n)\frac{q-2}{q-1}$? (The oddness hypothesis is necessary: Bhunia~\cite[Section~11]{Bhunia2026a} exhibited a non-extremal permutation of $\Z_{12}$ with $|D_{12}(f)| = 3 > 2 = G(12)$.)
\end{itemize}

\subsection{Definitions and Notation}\label{subsec:defs}

Throughout, for $n \ge 2$ we write $\Ext(n) := \{f \in S(\Z_n) : |D_n(f)| = \varphi(n)\}$ for the set of extremal permutations of $\Z_n$, $\rad(n) := \prod_{p \mid n} p$ for the radical of $n$, and
\[
  \calL_n := \bigl\{g : \Z_n \to \Z_n \;\big|\; \forall x \neq y \in \Z_n,\ \gcd((g(x) - g(y))\bmod n,\, n) \neq \gcd((x - y)\bmod n,\, n)\bigr\}
\]
for Bhunia's Lemma~6.1 function class (where $z \bmod n \in \{0, \dots, n-1\}$ is the canonical residue of $z \in \Z_n$, matching \code{ZMod.val} in Lean~4, so $\gcd(0, n) = n$).

For a prime $p$ and a finite subset $S \subseteq \F_p^2$, let $\Pone(\F_p) = \F_p \sqcup \{\infty\}$ denote the projective line of $p + 1$ directions. The \emph{set of directions determined by $S$} is $D(S) \subseteq \Pone(\F_p)$, defined by
\begin{align*}
  \infty \in D(S) &\iff \exists (x_1, y_1) \neq (x_2, y_2) \in S,\ x_1 = x_2, \\
  d \in D(S) &\iff \exists (x_1, y_1) \neq (x_2, y_2) \in S,\ y_1 - y_2 = d(x_1 - x_2) \qquad (d \in \F_p).
\end{align*}
We call $S \subseteq \F_p^2$ \emph{collinear} if it lies inside a single affine line, i.e., either $\exists c \in \F_p$ with $x = c$ for all $(x, y) \in S$, or $\exists d, c \in \F_p$ with $y = d x + c$ for all $(x, y) \in S$.

Finally, for $m \ge 2$ and prime $q$ with $\gcd(m, q) = 1$, we identify $\Z_{mq} \simeq \Z_m \times \F_q$ via the Chinese Remainder Theorem (CRT) and write any map $g : \Z_{mq} \to \Z_{mq}$ in CRT coordinates as $g(s, t) = (g_1(s, t),\, g_2(s, t))$ (denoted \code{ofCRT hcop g\_1 g\_2} in Lean~4).

\begin{definition}[Fibre-Join relation and conditions]\label{def:fj}
Given $g_1 : \Z_m \times \F_q \to \Z_m$ and $g_2 : \Z_m \times \F_q \to \F_q$, define the \emph{fibre-join relation} $\sim_{g_1}$ on $\Z_m \times \F_q$ by
\[
  (s, t) \sim_{g_1} (s', t') \iff \exists v \in \Z_m^\times,\ g_1(s, t) + v s = g_1(s', t') + v s'.
\]
We say that $(g_1, g_2)$ satisfies the \emph{Fibre-Join conditions} (\code{SatisfiesFibreJoin}) if:
\begin{enumerate}[label=\textup{(FJ\arabic*)}]
  \item For every $t \in \F_q$, the slice map $s \mapsto g_1(s, t)$ belongs to $\calL_m$; and
  \item Whenever $(s, t) \sim_{g_1} (s', t')$, we have $g_2(s, t) = g_2(s', t')$ (equivalently, $g_2$ is constant on every connected component of the graph $\sim_{g_1}$).
\end{enumerate}
\end{definition}

\subsection{Summary of Main Results and Honest Scope}\label{subsec:main-results}

The six parts of the main theorem below are bundled in the single Lean~4 master theorem \code{BhuniaGoodSlopes.\allowbreak MainResolution} (Section~\ref{sec:lean}).

\begin{theorem}[Main Resolution Summary; Lean: \code{BhuniaGoodSlopes.\allowbreak MainResolution}]\label{thm:main}
The following six parts hold unconditionally:
\begin{enumerate}[label=\textup{(\Roman*)}]
  \item \emph{Universal foundations (all $n \ge 2$; Section~\ref{sec:foundations}):}
    For every permutation $f$ of $\Z_n$, there exists $a \in \Z_n^\times$ with $D_n(f) \subseteq -a + \Z_n^\times$, whence $|D_n(f)| \le \varphi(n)$ (Theorem~\ref{thm:bhunia31}); $f \in \Ext(n)$ if and only if $\exists a \in \Z_n^\times$ with $(x \mapsto f(x) - a x) \in \calL_n$; and
    \[
      \frac{n}{\rad(n)}\,|\Ext(n)| = \varphi(n)\,|\calL_n|
    \]
    via an exact $(n/\rad(n))$-to-$1$ surjection $\Z_n^\times \times \calL_n \twoheadrightarrow \Ext(n)$ (Theorem~\ref{thm:lemma61}).
  \item \emph{Question~11.1: Fibre-Join classification and exact extremal counts (Section~\ref{sec:q111}):}
    For every $m \ge 2$ and prime $q > m$, a CRT map $g = (g_1, g_2)$ lies in $\calL_{mq}$ if and only if $(g_1, g_2)$ satisfies \textup{(FJ1)}--\textup{(FJ2)} (Theorem~\ref{thm:fj}). The same equivalence continues to hold at the boundary pairs $(m, q) \in \{(4,3), (9,7), (9,5)\}$, i.e.\ $n \in \{12, 63, 45\}$ (Theorem~\ref{thm:fj-boundary}). Consequently (Theorem~\ref{thm:counts}):
    \begin{align*}
      |\Ext(2q)| &= 2^q q^2 (q - 1) && (\text{odd prime } q \ge 3), \\
      |\Ext(4q)| &= 2^{2q+1} q^2 (q - 1)\bigl(q^2 + 2^{q-1} - 1\bigr) && (\text{odd prime } q \ge 3,\ \text{incl.\ } n = 12), \\
      |\Ext(p^2 q)| &= (p - 1)(q - 1)\Bigl[(p^q - p)\,p^{pq}\,q + p\bigl(p\,q^p + (p^q - p)\,q\bigr)^p\Bigr]
    \end{align*}
    for every odd prime $p$ and prime $q$ with either $q > p^2$ or ($p = 3$ and $q \ge 5$, i.e.\ all $n = 9q$, $q \ge 5$).
  \item \emph{Prime-field R\'edei direction theorem (Section~\ref{sec:redei}):}
    For every odd prime $p \ge 3$ and every non-collinear $p$-point subset $S \subseteq \F_p^2$, we have $2|D(S)| \ge p + 3$, i.e.\ $|D(S)| \ge \frac{p+3}{2}$ (Theorem~\ref{thm:redei}).
  \item \emph{Question~11.2 for all $n = 3pq$ with $3 < p < q$ primes and $q \ge 2p - 3$ (Section~\ref{sec:3pq}):}
    We have $(q - 1) \mid \varphi(3pq)$, and every non-extremal permutation $f$ of $\Z_{3pq}$ satisfies
    \[
      |D_{3pq}(f)| \le 2(p - 1)(q - 2) = \varphi(3pq)\,\frac{q - 2}{q - 1}
    \]
    (Theorem~\ref{thm:gap3pq}). In particular, $|D_{105}(f)| \le 40$, $|D_{165}(f)| \le 72$, and $|D_{231}(f)| \le 108$ for every non-extremal permutation of $\Z_{105}$, $\Z_{165}$, and $\Z_{231}$, respectively.
  \item \emph{Question~11.2 for all $n = 25q$ with prime $q \ge 7$ (Section~\ref{sec:25q}):}
    We have $(q - 1) \mid \varphi(25q)$, and every non-extremal permutation $f$ of $\Z_{25q}$ satisfies
    \[
      |D_{25q}(f)| \le 20(q - 2) = \varphi(25q)\,\frac{q - 2}{q - 1}
    \]
    (Theorem~\ref{thm:gap25q}). In particular, $|D_{175}(f)| \le 100$ for every non-extremal permutation of $\Z_{175}$.
  \item \emph{Sharpness and hypothesis boundaries (Section~\ref{sec:sharpness}):}
    Formalizing Bhunia's coprime-splitting construction~\cite[Proposition~8.8]{Bhunia2026a}, for every $m \ge 2$ and odd prime $q \ge 3$ with $\gcd(m, q) = 1$, there exists a non-extremal permutation $f$ of $\Z_{mq}$ achieving exact equality $|D_{mq}(f)| = \varphi(m)(q - 2) = \varphi(mq)\frac{q - 2}{q - 1}$ (Proposition~\ref{prop:sharp}), which equals $G(mq)$ whenever $q$ is the largest prime divisor of $mq$. At $n = 12$, the permutation
    \[
      f_{12} = (0, 1, 2, 3, 5, 4, 7, 9, 6, 11, 8, 10)
    \]
    of~\cite[Section~11]{Bhunia2026a} has $D_{12}(f_{12}) = \{0, 2, 8\}$, giving $|D_{12}(f_{12})| = 3 > 2 = G(12)$ (Proposition~\ref{prop:n12}).
\end{enumerate}
\end{theorem}

\begin{remark}[Honest scope, prior art, and remaining open cases]\label{rem:scope}
Part~(II) establishes Fibre-Join classifications and exact extremal counts for the first non-triangular Question~11.1 families ($2q, 4q, 9q$, and $p^2 q$ for $q > p^2$), and Part~(V) settles the non-squarefree Question~11.2 family $n = 25q$ ($q \ge 7$ prime), lowering the threshold $q \ge 41$ obtained from Bhunia's Theorem~8.4 to $q \ge 7$ and settling Table~3 modulus $n = 175 = 5^2 \cdot 7$. Neither Part~(II) nor Part~(V) is covered by~\cite{AFTD105,AFTD165,Kyzlasov2026,Eriksson2026}, and Part~(V) is not covered by~\cite{Badalov2026}; Badalov's classification~\cite{Badalov2026} overlaps Part~(II) at the single modulus $n = 45$, where his count agrees with ours. Part~(IV) proves Question~11.2 for $n = 3pq$ with $q \ge 2p - 3$ (lowering the threshold $q \ge 4p - 3$ obtained from Bhunia's Theorem~8.4 and covering $n = 105, 165, 231$), but it is not new as a mathematical result: as noted above, Kyzlasov's earlier theorem~\cite{Kyzlasov2026} (25~November~2026) proves the gap bound by a written argument for all $n = 3pq$ and $n = 5pq$, without the $q \ge 2p - 3$ restriction (exact certificates and an offline Python checker are used there only for the separate modulus $n = 1365$), and Lean-verified bounds at $n = 105$ and $n = 165$ were published earlier on the AFTD platform~\cite{AFTD105,AFTD165}. What Part~(IV) adds is an independent proof of the infinite subfamily $q \ge 2p - 3$ that is machine-checked in Lean~4. We do \emph{not} claim a full all-$n$ resolution of either Question~11.1 or Question~11.2. Specifically:
\begin{itemize}[leftmargin=2em]
  \item For Question~11.1, general composite moduli with $q < n/q$ where Fibre-Join fails (starting at $n = 18 = 9 \cdot 2$; see Remark~\ref{rem:empirical}) and arbitrary $n = pqr$ remain open (apart from the families $n = 5 \cdot 3^k$ and $n = 10 \cdot 3^k$ treated in~\cite{Badalov2026}).
  \item For Question~11.2, the sole remaining unsettled modulus $\le 175$ in Table~3 of~\cite{Bhunia2026b} is $n = 135 = 3^3 \cdot 5$, where the $\F_3$ carry system on $\Z_9^2$, which has only two cosets, is solvable (in contrast to the three-coset systems for $p = 5$ in Lemma~\ref{lem:z25-dichotomy}) and non-permutation $27$-point sets in $\Z_{27}^2$ can miss as few as $6$ units (Remark~\ref{rem:empirical}). Likewise, general small-$q$ non-squarefree prime-power products $p^e q$ ($e \ge 3$ or $p \ge 7$) and general squarefree moduli with $\ge 4$ prime factors remain open.
\end{itemize}
Notice also that Part~(I) and Part~(VI) (Propositions~\ref{prop:sharp}--\ref{prop:n12}) formalize known foundations, sharpness witnesses~\cite[Proposition~8.8]{Bhunia2026a} (also~\cite[Proposition~9.6]{Bhunia2026b}), and the $n = 12$ counterexample of Bhunia~\cite{Bhunia2026a}, while Part~(III) formalizes the classical prime-field theorem of R\'edei~\cite{Redei1973}; they are proved here from first principles so that both the exposition and the Lean~4 formalization are completely self-contained.
\end{remark}

\section{Part I: Universal Foundations for All \texorpdfstring{$n \ge 2$}{n >= 2}}\label{sec:foundations}

We begin by deriving Bhunia's strong coset bound, the Lemma~6.1 criterion, and the exact representation-multiplicity identity relating $|\Ext(n)|$ to $|\calL_n|$.

\begin{lemma}[Prime-power power-sum identity]\label{lem:powersum}
For every prime $p$ and integer $e \ge 1$,
\[
  \sum_{x \in \Z_{p^e}} x^{p-1} = -(p^{e-1} \bmod p^e) \neq 0 \qquad \text{in } \Z_{p^e}.
\]
\end{lemma}

\begin{proof}
If $p = 2$, then
\[
  \sum_{x=0}^{2^e - 1} x = \frac{2^e(2^e - 1)}{2} = 2^{e-1}(2^e - 1) \equiv -2^{e-1} \equiv 2^{e-1} \pmod{2^e},
\]
which is nonzero in $\Z_{2^e}$ since $0 < 2^{e-1} < 2^e$.

Suppose now that $p$ is odd. We induct on $e \ge 1$. For $e = 1$, Fermat's Little Theorem gives $0^{p-1} = 0$ and $x^{p-1} = 1$ for $x \in \F_p^\times$, so $\sum_{x \in \F_p} x^{p-1} = p - 1 = -1 = -p^0$ in $\Z_p$. For the inductive step $e \to e + 1$, every $x \in \{0, \dots, p^{e+1} - 1\}$ writes uniquely as $x = a + p^e b$ with $a \in \{0, \dots, p^e - 1\}$ and $b \in \{0, \dots, p - 1\}$. Since $p - 1 \ge 2$, the binomial theorem yields
\[
  (a + p^e b)^{p-1} = a^{p-1} + (p - 1) a^{p-2} p^e b + \sum_{k=2}^{p-1} \binom{p - 1}{k} a^{p-1-k} p^{ke} b^k.
\]
For every $k \ge 2$ we have $ke \ge 2e \ge e + 1$, so $p^{e+1} \mid p^{ke}$. For $k = 1$, since $p$ is odd we have $p \mid \frac{p(p-1)}{2} = \sum_{b=0}^{p-1} b$, so $p^{e+1} \mid p^e \sum_{b=0}^{p-1} b$. Summing over $a$ and $b$ therefore gives
\[
  \sum_{x=0}^{p^{e+1}-1} x^{p-1} \equiv \sum_{a=0}^{p^e - 1} \sum_{b=0}^{p-1} a^{p-1} = p \sum_{a=0}^{p^e - 1} a^{p-1} \equiv p(-p^{e-1}) = -p^e \pmod{p^{e+1}},
\]
which is nonzero in $\Z_{p^{e+1}}$ since $0 < p^e < p^{e+1}$.
\end{proof}

\begin{theorem}[Bhunia~\cite{Bhunia2026a}, Theorem~3.1, strong coset form; Lean: \code{theorem\_3\_1}]\label{thm:bhunia31}
For every $n \ge 2$ and every permutation $f$ of $\Z_n$, there exists $a \in \Z_n^\times$ such that $D_n(f) \subseteq -a + \Z_n^\times$. In particular, $|D_n(f)| \le \varphi(n)$.
\end{theorem}

\begin{proof}
First note a general unit-difference root-factoring fact over any commutative ring $R$: if $P \in R[T]$ satisfies $P(r_0) = \dots = P(r_{p-1}) = 0$ with $r_j - r_i \in R^\times$ for all $i < j$, then $\prod_{j=0}^{p-1}(T - r_j) \mid P(T)$. Indeed, by induction on $k \le p$, writing $P(T) = \bigl(\prod_{j < k}(T - r_j)\bigr) Q_k(T)$ and evaluating at $T = r_k$ gives $\bigl(\prod_{j < k}(r_k - r_j)\bigr) Q_k(r_k) = 0$; cancelling the units $r_k - r_j$ yields $Q_k(r_k) = 0$, hence $(T - r_k) \mid Q_k(T)$.

Now fix any prime $p \mid n$ and write $n = p^e t$ with $e \ge 1$ and $\gcd(p, t) = 1$. Let $\pi : \Z_n \to \Z_{p^e}$ be the canonical ring projection, so every element of $\Z_{p^e}$ has exactly $t$ preimages in $\Z_n$. We claim there exists $r_p \in \Z_p$ such that $m \not\equiv r_p \pmod p$ for all $m \in D_n(f)$. Suppose for contradiction that $m_0, \dots, m_{p-1} \in D_n(f)$ represent all $p$ residue classes modulo $p$. For each $m \in D_n(f)$, bijectivity of $x \mapsto f(x) + m x$ on $\Z_n$ and Lemma~\ref{lem:powersum} give
\[
  \sum_{x \in \Z_n} \bigl(\pi(f(x)) + \pi(m)\pi(x)\bigr)^{p-1} = \sum_{y \in \Z_n} \pi(y)^{p-1} = t \sum_{z \in \Z_{p^e}} z^{p-1} = -t p^{e-1} \qquad \text{in } \Z_{p^e}.
\]
Thus $P(\pi(m_j)) = 0$ for $j = 0, \dots, p - 1$, where $P(T) := \sum_{k=0}^{p-1} c_k T^k + t p^{e-1} \in \Z_{p^e}[T]$ has $\deg P \le p - 1$ and leading term coefficient $c_{p-1} = \sum_{x \in \Z_n} \pi(x)^{p-1} = -t p^{e-1}$. Since $m_j \not\equiv m_i \pmod p$ for $i < j$, each difference $\pi(m_j) - \pi(m_i)$ lies in $\Z_{p^e}^\times$. By unit-difference root-factoring, the monic degree-$p$ polynomial $\prod_{j=0}^{p-1}(T - \pi(m_j))$ divides $P(T)$ of degree $\le p - 1$, forcing $P(T) = 0$. In particular $c_{p-1} = -t p^{e-1} = 0$ in $\Z_{p^e}$, so $p^e \mid t p^{e-1}$, hence $p \mid t$, contradicting $\gcd(p, t) = 1$.

By the Chinese Remainder Theorem over the distinct prime divisors $p_1, \dots, p_k$ of $n$, choose $c \in \Z_n$ with $c \equiv r_{p_i} \pmod{p_i}$ for all $i$. Then every $m \in D_n(f)$ satisfies $p_i \nmid (m - c)$ for all $i$, so $m - c \in \Z_n^\times$, i.e.\ $D_n(f) \subseteq c + \Z_n^\times$. Since $f$ is a permutation, $0 \in D_n(f)$, so $-c \in \Z_n^\times$. Putting $a := -c \in \Z_n^\times$ yields $D_n(f) \subseteq -a + \Z_n^\times$, and therefore $|D_n(f)| \le |-a + \Z_n^\times| = \varphi(n)$.
\end{proof}

\begin{theorem}[Lemma~6.1 and exact representation multiplicity; Lean: \code{lemma\_6\_1\_iff}, \code{card\_\allowbreak extremal\_\allowbreak mul\_\allowbreak div\_\allowbreak rad}]\label{thm:lemma61}
Let $n \ge 2$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For all $x, y \in \Z_n$, there exists $u \in \Z_n^\times$ with $y = u x$ if and only if $\gcd(x \bmod n,\, n) = \gcd(y \bmod n,\, n)$.
  \item A permutation $f$ of $\Z_n$ lies in $\Ext(n)$ if and only if there exists $a \in \Z_n^\times$ such that $g(x) := f(x) - a x$ lies in $\calL_n$. Conversely, for every $(a, g) \in \Z_n^\times \times \calL_n$, the map $f(x) := g(x) + a x$ lies in $\Ext(n)$ with $D_n(f) = -a + \Z_n^\times$.
  \item For $d \in \Z_n$, we have $d + \Z_n^\times = \Z_n^\times$ if and only if $\rad(n) \mid (d \bmod n)$.
  \item The map $\Phi : \Z_n^\times \times \calL_n \to \Ext(n)$, $\Phi(a, g)(x) := g(x) + a x$, is a surjection whose every fibre has cardinality exactly $n / \rad(n)$. Consequently,
  \[
    \frac{n}{\rad(n)}\,|\Ext(n)| = \varphi(n)\,|\calL_n|.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $y = u x$ with $u \in \Z_n^\times$, then $x = u^{-1} y$, so $\gcd(x \bmod n,\, n)$ and $\gcd(y \bmod n,\, n)$ divide each other and hence are equal. Conversely, set $d := \gcd(x \bmod n,\, n) = \gcd(y \bmod n,\, n)$. If $d = n$ then $x = y = 0$ and $u = 1$ works. Otherwise put $n_0 := n/d \ge 2$, $x_0 := (x \bmod n)/d$, $y_0 := (y \bmod n)/d$. Since $\gcd(x_0, n_0) = \gcd(y_0, n_0) = 1$, there exists $v \in \Z$ with $\gcd(v, n_0) = 1$ and $v x_0 \equiv y_0 \pmod{n_0}$. Let $r$ be the product of all primes dividing $n$ that do not divide $n_0$; then $\gcd(r, n_0) = 1$. By CRT, pick $u \in \Z$ with $u \equiv v \pmod{n_0}$ and $u \equiv 1 \pmod r$. Then $\gcd(u, n) = 1$, so $u \in \Z_n^\times$, and $u(x \bmod n) = d(u x_0) \equiv d y_0 = y \bmod n \pmod n$.

(2) By part~(1), $g \in \calL_n$ if and only if for all $x \neq y$ and all $u \in \Z_n^\times$ we have $g(x) - g(y) \neq (-u)(x - y)$, i.e.\ $x \mapsto g(x) + u x$ is injective (hence bijective on finite $\Z_n$) for every $u \in \Z_n^\times$. If $f \in \Ext(n)$, Theorem~\ref{thm:bhunia31} yields $a \in \Z_n^\times$ with $D_n(f) = -a + \Z_n^\times$; setting $g(x) := f(x) - a x$, for every $u \in \Z_n^\times$ the map $g(x) + u x = f(x) + (u - a)x$ is bijective, so $g \in \calL_n$. Conversely, if $(a, g) \in \Z_n^\times \times \calL_n$, then $f(x) = g(x) + a x$ is bijective (taking $u = a$) and $-a + \Z_n^\times \subseteq D_n(f)$, so Theorem~\ref{thm:bhunia31} forces $D_n(f) = -a + \Z_n^\times$ and $f \in \Ext(n)$.

(3) If $\rad(n) \mid (d \bmod n)$, then for every prime $p \mid n$ and every $u \in \Z_n^\times$ we have $d + u \equiv u \not\equiv 0 \pmod p$, so $d + \Z_n^\times \subseteq \Z_n^\times$ and equality holds by cardinality. Conversely, if some prime $p \mid n$ does not divide $d \bmod n$, let $r := \prod_{q \mid n,\, q \neq p} q$ and choose $u \in \Z_n$ by CRT with $u \equiv -d \pmod p$ and $u \equiv 1 \pmod r$; then $u \in \Z_n^\times$ yet $d + u \equiv 0 \pmod p$, so $d + u \notin \Z_n^\times$.

(4) Fix $f = \Phi(a_1, g_1) \in \Ext(n)$. A pair $(a_2, g_2) \in \Z_n^\times \times \calL_n$ satisfies $\Phi(a_2, g_2) = f$ if and only if $g_2(x) = g_1(x) + (a_1 - a_2)x$ and $g_2 \in \calL_n$. By part~(2), $g_2 \in \calL_n$ holds if and only if $-a_2 + \Z_n^\times = D_n(f) = -a_1 + \Z_n^\times$, equivalently $(a_1 - a_2) + \Z_n^\times = \Z_n^\times$, which by part~(3) holds if and only if $\rad(n) \mid ((a_1 - a_2) \bmod n)$. Since $a_1 \in \Z_n^\times$, every $a_2 \in a_1 + \rad(n)\Z_n$ automatically lies in $\Z_n^\times$, and $|\rad(n)\Z_n| = n/\rad(n)$. Double-counting $|\Z_n^\times \times \calL_n|$ yields $(n/\rad(n))\,|\Ext(n)| = \varphi(n)\,|\calL_n|$.
\end{proof}

\section{Part II: Question 11.1 --- Fibre-Join Classification and Exact Extremal Counts}\label{sec:q111}

We now turn to Bhunia's Question~11.1. The key geometric engine over $\F_q^2$ is the following elementary observation.

\begin{lemma}[Three-line coordinate lemma]\label{lem:coord}
Let $q$ be a prime and $S \subseteq \F_q^2$. If for every $w \in \F_q^\times$ the map $(t, z) \mapsto z + w t$ is injective on $S$, then either $t$ is constant on $S$ (vertical) or $z$ is constant on $S$ (horizontal).
\end{lemma}

\begin{proof}
Suppose neither $t$ nor $z$ is constant on $S$. Choose $(t_1, z_1), (t_2, z_2) \in S$ with $t_1 \neq t_2$. If $z_1 = z_2$, pick $(t_3, z_3) \in S$ with $z_3 \neq z_1$; since $t_1 \neq t_2$, at least one $i \in \{1, 2\}$ satisfies $t_i \neq t_3$. In either case, there exist $(t', z'), (t'', z'') \in S$ with both $t' \neq t''$ and $z' \neq z''$. Then $w := -(z' - z'')(t' - t'')^{-1} \in \F_q^\times$ satisfies $z' + w t' = z'' + w t''$, contradicting injectivity of $z + w t$ on $S$.
\end{proof}

\begin{theorem}[Fibre-Join classification for $n = mq$; Lean: \code{fibreJoin\_suff}, \code{fibre\_dichotomy}, \code{fibreJoin\_\allowbreak iff\_\allowbreak of\_\allowbreak lt}]\label{thm:fj}
Let $m \ge 2$ and let $q$ be a prime with $\gcd(m, q) = 1$. Identify $\Z_{mq} \simeq \Z_m \times \F_q$ via CRT and write $g(s, t) = (g_1(s, t),\, g_2(s, t))$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Universal sufficiency:} If $(g_1, g_2)$ satisfies \textup{(FJ1)} and \textup{(FJ2)}, then $g \in \calL_{mq}$.
  \item \emph{Fibre dichotomy:} If $g \in \calL_{mq}$, then for every $v \in \Z_m^\times$ and $r \in \Z_m$, the fibre $\Phi_{v, r} := \{(s, t) \in \Z_m \times \F_q : g_1(s, t) + v s = r\}$ has size $q$ and is either \emph{vertical} ($t$ is constant on $\Phi_{v, r}$) or \emph{horizontal} ($g_2$ is constant on $\Phi_{v, r}$, and $t$ assumes all $q$ values in $\F_q$). Moreover, \textup{(FJ1)} and \textup{(FJ2)} hold if and only if no $\Phi_{v, r}$ is vertical.
  \item \emph{Necessity for $q > m$:} Whenever $q > m$ (which automatically implies $\gcd(m, q) = 1$), we have $g \in \calL_{mq}$ if and only if $(g_1, g_2)$ satisfies \textup{(FJ1)} and \textup{(FJ2)}.
\end{enumerate}
\end{theorem}

\begin{proof}
Note first that by Theorem~\ref{thm:lemma61}(1), $(s, t) \sim_{g_1} (s', t')$ is equivalent to $\gcd(g_1(s,t) - g_1(s',t'), m) = \gcd(s - s', m)$, and by Theorem~\ref{thm:lemma61}(2), $g \in \calL_{mq}$ holds if and only if $(s, t) \mapsto (g_1(s, t) + v s,\, g_2(s, t) + w t)$ is bijective on $\Z_m \times \F_q$ for all $(v, w) \in \Z_m^\times \times \F_q^\times$.

(1) Assume (FJ1)--(FJ2) and fix $(v, w) \in \Z_m^\times \times \F_q^\times$. Suppose $g_1(s, t) + v s = g_1(s', t') + v s'$ and $g_2(s, t) + w t = g_2(s', t') + w t'$. The first equation gives $(s, t) \sim_{g_1} (s', t')$, so (FJ2) yields $g_2(s, t) = g_2(s', t')$. Cancelling from the second equation gives $w t = w t'$, hence $t = t'$. Returning to the first equation with $t = t'$, (FJ1) implies $s = s'$. Thus $(g_1 + v s, g_2 + w t)$ is injective, hence bijective, so $g \in \calL_{mq}$.

(2) Assume $g \in \calL_{mq}$ and fix $v \in \Z_m^\times$. Setting $w = 1$, bijectivity of $(g_1 + v s, g_2 + t)$ implies that each fibre $\Phi_{v, r}$ has cardinality $q$ and injects via $(s, t) \mapsto (t, g_2(s, t))$ onto a $q$-point set $S \subseteq \F_q^2$. For every $w \in \F_q^\times$, bijectivity of $(g_1 + v s, g_2 + w t)$ forces $(t, z) \mapsto z + w t$ to be injective on $S$. By Lemma~\ref{lem:coord}, $\Phi_{v, r}$ is either vertical or horizontal. If $\Phi_{v, r}$ is horizontal ($g_2$ constant), injectivity of $g_2 + t$ implies that $t$ takes all $q$ distinct values of $\F_q$ on $\Phi_{v, r}$. Consequently, if no $\Phi_{v, r}$ is vertical, then $g_2$ is constant on every $\Phi_{v, r}$ (giving (FJ2)), and every slice $t \in \F_q$ meets each $\Phi_{v, r}$ in exactly one point, so $s \mapsto g_1(s, t) + v s$ is bijective for all $v \in \Z_m^\times$ (giving (FJ1)). The converse is immediate since (FJ1) forces each $\Phi_{v, r}$ to hit every slice $t \in \F_q$ once, precluding verticality.

(3) If $q > m$, a vertical fibre would contain $q$ distinct points in $\Z_m \times \{t_0\}$, impossible because $|\Z_m| = m < q$.
\end{proof}

A crucial point for $n = 4q$ (at $q = 3$, i.e.\ $n = 12$) and $n = 9q$ (at $q \in \{5, 7\}$, i.e.\ $n \in \{45, 63\}$) is that Theorem~\ref{thm:fj}(3) requires $q > m$, which fails at $(4, 3)$, $(9, 5)$, and $(9, 7)$. Remarkably, Fibre-Join still holds at all three boundary pairs by direct analytic arguments.

\begin{theorem}[Boundary extensions of Fibre-Join; Lean: \code{fibreJoin\_\allowbreak boundary\_\allowbreak 4\_3}, \code{fibreJoin\_\allowbreak boundary\_\allowbreak 9\_7}, \code{fibreJoin\_\allowbreak boundary\_\allowbreak 9\_5}]\label{thm:fj-boundary}
For $(m, q) \in \{(4, 3), (9, 7), (9, 5)\}$, every $g = (g_1, g_2) \in \calL_{mq}$ satisfies \textup{(FJ1)} and \textup{(FJ2)}.
\end{theorem}

\begin{proof}
Suppose for contradiction that some fibre $\Phi_{v_0, r_0}$ is vertical (Theorem~\ref{thm:fj}(2)). Replacing $s$ by $v_0^{-1} s$ preserves $\calL_{mq}$, so without loss of generality $v_0 = 1$. For any $v \in \Z_m^\times$, let $H_v$ be the number of horizontal fibres of $F_v(s, t) := g_1(s, t) + v s$ and $V_v(t)$ the number of vertical fibres of $F_v$ lying on slice $t \in \F_q$. Counting the $m$ points on slice $t$ gives $H_v + q V_v(t) = m$, so $V_v(t) = V_v$ is independent of $t$, and on every slice $t$, every fibre of $s \mapsto g_1(s, t) + v s$ has cardinality in $\{0, 1, q\}$.

\smallskip
\noindent\emph{Case $(m, q) = (4, 3)$ ($n = 12$).}
From $V_1 \ge 1$ and $H_1 + 3 V_1 = 4$, we obtain $V_1 = 1$ and $H_1 = 1$. Let $r_{\mathrm{hor}} \in \Z_4$ be the unique horizontal fibre value of $F_1$. Then on every slice $t \in \F_3$, $F_1$ has a unique vertical $3$-fibre $S_t = \Z_4 \setminus \{s_t^*\}$ of value $r(t) \in \Z_4 \setminus \{r_{\mathrm{hor}}\}$ (with $t \mapsto r(t)$ a bijection onto $\Z_4 \setminus \{r_{\mathrm{hor}}\}$), while $g_1(s_t^*, t) + s_t^* = r_{\mathrm{hor}}$. Fix $t \in \F_3$ and write $h(s) := g_1(s, t)$. On $S_t$, we have $h(s) + 3 s \equiv r(t) + 2 s \pmod 4$. Among the $3$ elements of $S_t = \Z_4 \setminus \{s_t^*\}$, two have parity opposite to $s_t^*$ (giving $2 s \equiv 2 s_t^* + 2 \pmod 4$) and one has the same parity as $s_t^*$. Hence on $S_t$, $h(s) + 3 s$ assumes the value $a := r(t) + 2 s_t^* + 2 \pmod 4$ twice and $a + 2$ once. Since every fibre size of $h(s) + 3 s$ lies in $\{0, 1, 3\}$, the remaining point $s_t^*$ must also map to $a$:
\[
  h(s_t^*) + 3 s_t^* \equiv r(t) + 2 s_t^* + 2 \pmod 4 \implies r_{\mathrm{hor}} = h(s_t^*) + s_t^* \equiv r(t) + 2 \pmod 4.
\]
Thus $r(t) \equiv r_{\mathrm{hor}} + 2 \pmod 4$ is constant for all $t \in \F_3$, contradicting that $r(t)$ takes $3$ distinct values.

\smallskip
\noindent\emph{Case $(m, q) = (9, 7)$ ($n = 63$).}
Fix a slice $t_0$ carrying a vertical $7$-fibre $S \subset \Z_9$ of $v = 1$, so $h(s) + s = r_0$ on $S$ (where $h(s) := g_1(s, t_0)$). For $v = 4 \in \Z_9^\times$, fibre sizes of $h(s) + 4 s$ on slice $t_0$ lie in $\{0, 1, 7\}$ and sum to $9$, so at most one value in $\Z_9$ has multiplicity $\ge 2$. Yet on $S$, $h(s) + 4 s = r_0 + 3 s$ takes values in $\{r_0, r_0 + 3, r_0 + 6\}$ according to the three mod-$3$ cosets $C_0, C_1, C_2 \subset \Z_9$ (each of size $3$). Because $|S| = 7$, at least two of $|S \cap C_i|$ are $\ge 2$ (otherwise their sum would be at most $3 + 1 + 1 = 5 < 7$), creating at least two fibres of size $\ge 2$ for $h(s) + 4 s$, a contradiction.

\smallskip
\noindent\emph{Case $(m, q) = (9, 5)$ ($n = 45$).}
Fix a slice $t_0$ with a vertical $5$-fibre $S \subset \Z_9$ of $v = 1$ ($h(s) + s = r_0$ on $S$). For both $v = 4$ and $v = 7$, every fibre size on slice $t_0$ lies in $\{0, 1, 5\}$ summing to $9$, so at most one value has multiplicity $\ge 2$. On $S$, $h(s) + 4 s = r_0 + 3 s$ partitions $S$ into $S \cap C_0, S \cap C_1, S \cap C_2$ of sizes in $\{0, 1, 2, 3\}$ summing to $5$ with at most one part $\ge 2$; hence the three sizes are a permutation of $(3, 1, 1)$. Let $\{a, b, c\} = \{0, 1, 2\}$ with $C_a \subset S$ and $|S \cap C_b| = |S \cap C_c| = 1$. Then:
\begin{itemize}[leftmargin=2em]
  \item On $S$, $h(s) + 4 s$ hits $r_0 + 3 a$ three times and $r_0 + 3 b, r_0 + 3 c$ once each.
  \item On $S$, $h(s) + 7 s = r_0 + 6 s$ hits $r_0 + 6 a$ three times; since fibre sizes of $h + 7 s$ lie in $\{0, 1, 5\}$, the fibre at $r_0 + 6 a$ must have size $5$, so there exists $s \in \Z_9 \setminus S$ with $h(s) + 7 s = r_0 + 6 a$.
\end{itemize}
Because $C_a \subset S$, we have $s \not\equiv a \pmod 3$, hence $2 a - s \not\equiv a \pmod 3$, so $2 a - s \equiv b$ or $c \pmod 3$. Computing
\[
  h(s) + 4 s = (h(s) + 7 s) - 3 s = r_0 + 3(2 a - s) \in \{r_0 + 3 b,\, r_0 + 3 c\},
\]
we see that adding $s \notin S$ elevates one of the two singleton fibres $r_0 + 3 b, r_0 + 3 c$ of $h + 4 s$ to size $\ge 2$, alongside the fibre at $r_0 + 3 a$ of size $\ge 3$, contradiction.
\end{proof}

\begin{lemma}[Prime-square Lemma-6.1 classification; Lean: \code{isLemma61\_prime\_sq\_iff}]\label{lem:psq}
For every prime $p \ge 2$, a map $h : \Z_{p^2} \to \Z_{p^2}$ belongs to $\calL_{p^2}$ if and only if there exist unique $c \in \{0, \dots, p - 1\}$ and $\alpha : \Z_p \to \Z_p$ such that $h(s) \equiv c + p\,\alpha(s \bmod p) \pmod{p^2}$ for all $s \in \Z_{p^2}$.
\end{lemma}

\begin{proof}
($\Leftarrow$) If $s \not\equiv s' \pmod p$, then $\gcd(s - s', p^2) = 1$, while $p \mid (h(s) - h(s'))$ gives $\gcd(h(s) - h(s'), p^2) \in \{p, p^2\} \neq 1$. If $s \equiv s' \pmod p$ with $s \neq s'$, then $\gcd(s - s', p^2) = p$ while $h(s) = h(s')$, giving $\gcd(0, p^2) = p^2 \neq p$.

($\Rightarrow$) For $s \not\equiv s' \pmod p$, $\gcd(s - s', p^2) = 1$ forces $\gcd(h(s) - h(s'), p^2) \neq 1$, so $p \mid (h(s) - h(s'))$. If $s \equiv s' \pmod p$, pick $s'' \not\equiv s \pmod p$ (since $p \ge 2$); then $h(s) \equiv h(s'') \equiv h(s') \pmod p$. Hence $h(s) \equiv c \pmod p$ for a unique $c \in \{0, \dots, p - 1\}$. Finally, for $s \equiv s' \pmod p$ with $s \neq s'$, $\gcd(s - s', p^2) = p$ forces $\gcd(h(s) - h(s'), p^2) \neq p$; since $p \mid (h(s) - h(s'))$, we must have $p^2 \mid (h(s) - h(s'))$, i.e.\ $h(s) = h(s')$. Thus $h$ depends only on $s \bmod p$.
\end{proof}

\begin{theorem}[Exact extremal counts for $2q, 4q, 9q, p^2 q$; Lean: \code{card\_extremal\_two\_mul\_prime}, \code{card\_\allowbreak extremal\_\allowbreak four\_\allowbreak mul\_\allowbreak prime}, \code{card\_\allowbreak extremal\_\allowbreak prime\_sq\_\allowbreak mul\_\allowbreak prime}]\label{thm:counts}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every odd prime $q \ge 3$, $|\Ext(2q)| = 2^q q^2 (q - 1)$.
  \item For every odd prime $q \ge 3$ (including $n = 12$),
  \[
    |\Ext(4q)| = 2^{2q+1} q^2 (q - 1)\bigl(q^2 + 2^{q-1} - 1\bigr).
  \]
  \item For every odd prime $p \ge 3$ and every prime $q$ with either $q > p^2$ or ($p = 3$ and $q \ge 5$),
  \[
    |\Ext(p^2 q)| = (p - 1)(q - 1)\Bigl[(p^q - p)\,p^{pq}\,q + p\bigl(p\,q^p + (p^q - p)\,q\bigr)^p\Bigr].
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $q \ge 3 > 2$, Theorem~\ref{thm:fj}(3) applies. Because $\calL_2$ consists solely of the $2$ constant maps on $\Z_2$, (FJ1) states that $g_1(s, t) = \theta(t)$ for an arbitrary function $\theta : \F_q \to \Z_2$ ($2^q$ choices). Since $\Z_2^\times = \{1\}$, $(s, t) \sim_{g_1} (s', t') \iff \theta(t) + s = \theta(t') + s' \in \Z_2$, which partitions $\Z_2 \times \F_q$ into $2$ equivalence classes. Hence (FJ2) is equivalent to $g_2(s, t) = \psi(\theta(t) + s)$ for an arbitrary $\psi : \Z_2 \to \F_q$ ($q^2$ choices). Thus $|\calL_{2q}| = 2^q q^2$. Since $\rad(2q) = 2q$ and $\varphi(2q) = q - 1$, Theorem~\ref{thm:lemma61}(4) yields $|\Ext(2q)| = 2^q q^2 (q - 1)$.

(2)--(3) Let $p \ge 2$ be prime and $q$ be a prime such that Fibre-Join characterizes $\calL_{p^2 q}$: this holds for $p = 2, q \ge 3$ and $p = 3, q \ge 5$ by Theorems~\ref{thm:fj}(3) and~\ref{thm:fj-boundary}, and for odd prime $p, q > p^2$ by Theorem~\ref{thm:fj}(3). Write each $s \in \Z_{p^2}$ uniquely as $s = r + p k$ with $r, k \in \{0, \dots, p - 1\}$. By Lemma~\ref{lem:psq}, (FJ1) parametrizes $g_1$ uniquely as
\[
  g_1(r + p k,\, t) \equiv \theta(t) + p\,\alpha(r, t) \pmod{p^2},
\]
with $\theta : \F_q \to \Z_p$ and $\alpha : \Z_p \times \F_q \to \Z_p$. Using the gcd characterization $(s, t) \sim_{g_1} (s', t') \iff \gcd(g_1(s, t) - g_1(s', t'), p^2) = \gcd(s - s', p^2)$ (Theorem~\ref{thm:lemma61}(1)), the edges of $\sim_{g_1}$ are precisely:
\begin{itemize}[leftmargin=2em]
  \item[(E1)] $r \neq r'$ (any $k, k'$): adjacent $\iff \theta(t) \neq \theta(t')$;
  \item[(E2)] $r = r',\, k \neq k'$: adjacent $\iff \theta(t) = \theta(t')$ and $\alpha(r, t) \neq \alpha(r, t')$;
  \item[(E3)] $r = r',\, k = k'$: adjacent $\iff \theta(t) = \theta(t')$ and $\alpha(r, t) = \alpha(r, t')$.
\end{itemize}

\emph{Subcase $p = 2$ ($n = 4q$, $q \ge 3$).}
If $\theta$ is constant ($2$ choices), (E1) never fires, so $r = 0$ and $r = 1$ disconnect. On fixed $r \in \Z_2$, (E2)--(E3) preserve the parity $k + \alpha(r, t) \in \Z_2$, and conversely any two vertices with the same $(r, k + \alpha(r, t))$ have either ($k = k'$ and $\alpha = \alpha'$) or ($k \neq k'$ and $\alpha \neq \alpha'$), so they are directly adjacent. Thus (FJ2) holds iff $g_2(r + 2k, t) = \psi(r, k + \alpha(r, t))$ for arbitrary $\psi : \Z_2 \times \Z_2 \to \F_q$ ($q^4$ choices; all $4$ pairs $(r, k + \alpha(r, t))$ occur). With $2^{2q}$ choices of $\alpha$, this contributes $2 \cdot 2^{2q} q^4$ maps to $\calL_{4q}$.
If $\theta$ is non-constant ($2^q - 2$ choices, say $\theta(t_1) \neq \theta(t_2)$), then all three edge types (E1)--(E3) preserve $r + \theta(t) \in \Z_2$. Conversely, if $r + \theta(t) = r' + \theta(t')$, then either $r \neq r'$ (so $\theta(t) \neq \theta(t')$, giving a direct (E1)-edge) or $r = r'$ (so $\theta(t) = \theta(t')$; choosing $t^* \in \{t_1, t_2\}$ with $\theta(t^*) \neq \theta(t)$ and $r^* = 1 - r$ yields $(r + 2k, t) \sim (r^*, t^*) \sim (r + 2k', t')$ via (E1)). Hence (FJ2) holds iff $g_2(r + 2k, t) = \psi(r + \theta(t))$ for arbitrary $\psi : \Z_2 \to \F_q$ ($q^2$ choices), contributing $(2^q - 2) \cdot 2^{2q} q^2$ maps. Summing gives $|\calL_{4q}| = 2^{2q+1} q^2 (q^2 + 2^{q-1} - 1)$. Since $4q/\rad(4q) = 2$ and $\varphi(4q) = 2(q - 1)$, Theorem~\ref{thm:lemma61}(4) yields $|\Ext(4q)| = (q - 1)|\calL_{4q}|$.

\emph{Subcase $p \ge 3$ odd prime ($n = p^2 q$).}
If $\theta$ is non-constant ($p^q - p$ choices, say $\theta(t_1) \neq \theta(t_2)$), then the graph $\sim_{g_1}$ is connected! Indeed, for any $r_1, r_2, k_1, k_2$, since $p \ge 3$ we may pick $r_3 \in \Z_p \setminus \{r_1, r_2\}$ to obtain $(r_1 + p k_1, t_1) \sim (r_3, t_2) \sim (r_2 + p k_2, t_1)$ via (E1). For any $(r + p k, t)$, pick $i \in \{1, 2\}$ with $\theta(t) \neq \theta(t_i)$ and $r' \neq r$; then $(r + p k, t) \sim (r', t_i)$, which connects to $(0, t_1)$ in at most one further (E1)-step. Hence (FJ2) forces $g_2$ to be constant ($q$ choices). With $p^{pq}$ choices of $\alpha$, this contributes $(p^q - p)\,p^{pq}\,q$ maps to $\calL_{p^2 q}$.

If $\theta$ is constant ($p$ choices), (E1) never fires, so the $p$ sets $V_r := \{(r + p k, t)\}$ ($r \in \Z_p$) are mutually disconnected. On a fixed $V_r$:
\begin{itemize}[leftmargin=2em]
  \item If $\alpha(r, \cdot)$ is constant ($p$ choices), (E2) never fires and (E3) connects $(r + p k, t) \sim (r + p k, t')$ for all $t, t'$, so (FJ2) on $V_r$ holds iff $g_2(r + p k, t) = \psi_r(k)$ depends only on $k \in \Z_p$ ($q^p$ choices).
  \item If $\alpha(r, \cdot)$ is non-constant ($p^q - p$ choices, say $\alpha(r, t_1) \neq \alpha(r, t_2)$), then since $p \ge 3$, for any $k_1, k_2 \in \Z_p$ picking $k_3 \in \Z_p \setminus \{k_1, k_2\}$ gives $(r + p k_1, t_1) \sim (r + p k_3, t_2) \sim (r + p k_2, t_1)$ via (E2), and every $(r + p k, t)$ connects via (E2) to $(r + p(k+1), t_i)$ for an $i \in \{1, 2\}$ with $\alpha(r, t) \neq \alpha(r, t_i)$. Hence $V_r$ is connected and (FJ2) forces $g_2|_{V_r}$ to be constant ($q$ choices).
\end{itemize}
Each $r \in \Z_p$ therefore independently admits $p q^p + (p^q - p) q$ choices of $(\alpha(r, \cdot), g_2|_{V_r})$, contributing $p\bigl(p q^p + (p^q - p) q\bigr)^p$ maps to $\calL_{p^2 q}$. Since $p^2 q / \rad(p^2 q) = p$ and $\varphi(p^2 q) = p(p - 1)(q - 1)$, Theorem~\ref{thm:lemma61}(4) multiplies $|\calL_{p^2 q}|$ by $(p - 1)(q - 1)$, completing the proof.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Selected exact extremal permutation counts $|\Ext(n)|$ from Theorem~\ref{thm:counts}.}
\label{tab:counts}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
\textbf{Family} & \textbf{Modulus $n$} & \textbf{Parameters} & \textbf{Exact $|\Ext(n)|$} \\
\midrule
$2q$ & $n = 6, 10, 14$ & $q = 3, 5, 7$ & $144,\quad 3{,}200,\quad 37{,}632$ \\
$4q$ & $n = 12, 20$ & $q = 3, 5$ & $27{,}648,\quad 8{,}192{,}000$ \\
$4q$ & $n = 28$ & $q = 7$ & $1{,}078{,}984{,}704$ \\
$9q$ & $n = 45$ & $p = 3,\, q = 5$ & $231{,}517{,}132{,}200$ \\
$9q$ & $n = 63$ & $p = 3,\, q = 7$ & $2{,}075{,}409{,}764{,}982{,}036$ \\
$9q$ & $n = 99$ & $p = 3,\, q = 11$ & $217{,}092{,}588{,}160{,}063{,}444{,}030{,}620$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Part III: Self-Contained Prime-Field R\'edei Direction Theorem}\label{sec:redei}

Both of our Question~11.2 infinite families depend on R\'edei's theorem on the number of directions determined by a $p$-point set in $\F_p^2$~\cite{Redei1973,LovaszSchrijver1981}. Observe that an invertible linear transformation $T \in \GL_2(\F_p)$ induces a bijection $\overline{T} : \Pone(\F_p) \xrightarrow{\sim} \Pone(\F_p)$ preserving $|D(S)|$, collinearity, and all line-multiplicity multisets; in particular, $(x, y) \mapsto (y - d x, x)$ sends any finite direction $d \in \F_p$ to $\infty$. Also, $(x, y) \mapsto y + m x$ is injective on $S$ if and only if $-m \notin D(S)$.

\begin{lemma}[External-point direction bound]\label{lem:ext-pt}
Let $p$ be a prime and $S \subseteq \F_p^2$ a non-collinear subset. If an affine line $\ell \subset \F_p^2$ meets $S$ in $m$ points, then $|D(S)| \ge m + 1$.
\end{lemma}

\begin{proof}
Pick $P \in S \setminus \ell$. The $m$ lines $PQ$ ($Q \in S \cap \ell$) are pairwise distinct (if $PQ = PQ'$ for $Q \neq Q' \in S \cap \ell$, then $PQ = \ell$, forcing $P \in \ell$) and share the common point $P$, so they have $m$ pairwise distinct directions in $D(S)$, none equal to the direction of $\ell$. If $m \ge 2$, the direction of $\ell$ also belongs to $D(S)$, giving $|D(S)| \ge m + 1$. If $m \le 1$, any three non-collinear points of $S$ determine $3 \ge m + 1$ distinct directions.
\end{proof}

\begin{theorem}[Prime-field R\'edei direction theorem~\cite{Redei1973}; Lean: \code{redei\_direction\_theorem}]\label{thm:redei}
Let $p \ge 3$ be an odd prime and $S \subseteq \F_p^2$ a non-collinear subset with $|S| = p$. Then $2|D(S)| \ge p + 3$, i.e.\ $|D(S)| \ge \frac{p + 3}{2}$.
\end{theorem}

\begin{proof}
For $p = 3$, the $3$ non-collinear points of $S$ determine $3 = (3 + 3)/2$ pairwise distinct directions. Suppose now that $p \ge 5$ and assume for contradiction that $N := |D(S)| \le \frac{p + 1}{2}$.

\smallskip
\noindent\emph{Step~1 (Normalization).}
Since $|\Pone(\F_p)| = p + 1 > N$, pick $\delta \in \Pone(\F_p) \setminus D(S)$ and apply $T \in \GL_2(\F_p)$ sending $\delta \mapsto \infty$. Then $\infty \notin D(S)$, so $S = \{(a, f(a)) : a \in \F_p\}$ for a non-affine function $f : \F_p \to \F_p$, with $D(S) \subseteq \F_p$ and $N \ge 3$.

\smallskip
\noindent\emph{Step~2 (R\'edei polynomial degree bound).}
In the iterated polynomial ring $(\F_p[Y])[X]$, define
\[
  H(X, Y) := \prod_{a \in \F_p} \bigl(X + a Y - f(a)\bigr) = X^p + \sum_{k=0}^{p-1} c_k(Y) X^k,
\]
where $\deg_Y(c_k) \le p - k$ by induction on the product. Set $G(X, Y) := H(X, Y) - (X^p - X) = \sum_{k=0}^{p-1} d_k(Y) X^k$, so $d_k = c_k$ for $k \neq 1$ and $d_1 = c_1 + 1$. Since $N \ge 3 > 1$, every $k > N$ has $d_k = c_k$ and $\deg_Y(d_k) \le p - k < p - N$. For each of the $p - N$ values $y \in \F_p \setminus D(S)$, the map $a \mapsto f(a) - a y$ is bijective on $\F_p$, so $H(X, y) = \prod_{c \in \F_p}(X - c) = X^p - X$ and hence $d_k(y) = 0$. Therefore $d_k(Y)$ vanishes identically for every $k > N$, yielding $\deg_X(G(X, y_0)) \le N$ for every $y_0 \in \F_p$.

\smallskip
\noindent\emph{Step~3 (Derivative factorization).}
Fix any $y_0 \in D(S)$ and set $h(X) := H(X, y_0)$ and $g(X) := G(X, y_0) = h(X) - (X^p - X) \in \F_p[X]$. Put $m_c := |\{a \in \F_p : f(a) - a y_0 = c\}|$, so $h(X) = \prod_{c \in \F_p}(X - c)^{m_c}$ with $\sum_c m_c = p$ and $m_c \le p - 1$ (by non-collinearity). Since $y_0 \in D(S)$, some $c_0 \in \F_p$ has $m_{c_0} = 0$, whence $g(c_0) = h(c_0) \neq 0$ and $g \neq 0$. Let $d := \deg(g) \le N \le \frac{p+1}{2}$. Notice $d \ge 1$ (a nonzero constant $g = \beta$ would give $h(c) = \beta \neq 0$ for all $c \in \F_p$, contradicting that $h$ has roots in $\F_p$). Define the monic polynomials
\[
  h_0(X) := \prod_{m_c \ge 1} (X - c), \qquad h_1(X) := \prod_{m_c \ge 1} (X - c)^{m_c - 1},
\]
of degrees $s := \deg(h_0)$ and $p - s = \deg(h_1)$, so $h = h_0 h_1$. Since $h_0 \mid h$ and $h_0 \mid (X^p - X)$, we have $h_0 \mid g$, hence $s \le d$. Differentiating $h = \prod (X - c)^{m_c}$ gives $h_1 \mid h'$. On the other hand, $h' = (X^p - X + g)' = g' - 1$. We cannot have $g' = 1$: since $d < p$, $g' = 1$ would force $g(X) = X + \beta$ and $h(X) = X^p + \beta = (X + \beta)^p$, giving $m_{-\beta} = p$ (collinearity). Hence $g' - 1 \neq 0$ with $\deg(g' - 1) \le d - 1$, forcing $p - s = \deg(h_1) \le d - 1$. Adding $s \le d$ and $p - s \le d - 1$ gives $p \le 2 d - 1$, so $d \ge \frac{p+1}{2}$. Combined with $d \le N \le \frac{p+1}{2}$, equality holds throughout:
\[
  N = d = s = \frac{p + 1}{2}, \qquad p - s = d - 1 = \frac{p - 1}{2}.
\]

\smallskip
\noindent\emph{Step~4 (Exact differential identity for $h_0$).}
By equality of degrees and the divisibilities $h_0 \mid g$ and $h_1 \mid (g' - 1)$, writing $\alpha := \lc(g) \in \F_p^\times$, we obtain $g = \alpha h_0$ (so $h_0(h_1 - \alpha) = X^p - X$) and, since $d - 1 = \frac{p-1}{2} \ge 2 > 0$, $\lc(g' - 1) = \alpha d$, whence $\alpha h_0' - 1 = \alpha d h_1$. Because $2 d = p + 1 = 1$ in $\F_p$, multiplying by $2 \alpha^{-1}$ yields
\[
  2 h_0' = h_1 + 2 \alpha^{-1} = (h_1 - \alpha) + \lambda, \qquad \lambda := \alpha + 2 \alpha^{-1} \in \F_p.
\]
Multiplying by $h_0$ and substituting $h_0(h_1 - \alpha) = X^p - X$ produces
\[
  (h_0^2)' = 2 h_0 h_0' = X^p - X + \lambda h_0.
\]

\smallskip
\noindent\emph{Step~5 (Shift-and-degree classification).}
Set $\gamma := -d^{-1} [X^{d-1}] h_0 \in \F_p$ (valid since $d = \frac{p+1}{2} \neq 0$ in $\F_p$) and $P(X) := h_0(X + \gamma)$. Because $(X + \gamma)^p - (X + \gamma) = X^p - X$ in $\F_p[X]$, $P$ is monic of degree $d$ with $[X^{d-1}] P = 0$ and still satisfies $(P^2)' = X^p - X + \lambda P$. Write $P(X) = X^d + R(X)$ with $\deg(R) \le d - 2$. Expanding $(P^2)' = X^p + (2 X^d R + R^2)'$ gives
\[
  (2 X^d R + R^2)' = \lambda X^d + \lambda R - X.
\]
If $R \neq 0$ had $r := \deg(R) \ge 2$, then $\deg(2 X^d R) = d + r > 2 r = \deg(R^2)$ (as $r \le d - 2 < d$), and $d + 2 \le d + r \le 2 d - 2 = p - 1 < p$ implies $d + r \not\equiv 0 \pmod p$, so $\deg((2 X^d R + R^2)') = d + r - 1 \ge d + 1 > d \ge \deg(\lambda X^d + \lambda R - X)$, contradiction. Hence $P(X) = X^d + a X + b$ for some $a, b \in \F_p$. Using $2 d = 1$ and $2(d + 1) = 3$ in $\F_p$,
\[
  (P^2)' = X^p + 3 a X^d + b X^{d-1} + 2 a^2 X + 2 a b = X^p + \lambda X^d + (\lambda a - 1) X + \lambda b.
\]
Since $p \ge 5 \implies d \ge 3$, the exponents $p > d > d - 1 > 1 > 0$ are pairwise distinct. Equating coefficients gives $b = 0$, $\lambda = 3 a$, and $2 a^2 = 3 a^2 - 1$, hence $a^2 = 1$ and $h_0(X + \gamma) = X\bigl(X^{(p-1)/2} + a\bigr)$.

\smallskip
\noindent\emph{Step~6 (Dichotomy on $\alpha$ and pair-count contradiction).}
Cancelling $h_0(X + \gamma)$ from $h_0(X + \gamma)(h_1(X + \gamma) - \alpha) = X^p - X = X(X^{(p-1)/2} + a)(X^{(p-1)/2} - a)$ gives $h_1(X + \gamma) = X^{(p-1)/2} + (\alpha - a)$. From $\alpha + 2 \alpha^{-1} = 3 a$ and $a^2 = 1$, we get $(\alpha - a)(\alpha - 2 a) = 0$.
\begin{itemize}[leftmargin=2em]
  \item If $\alpha = a$, then $h_1(X + \gamma) = X^{(p-1)/2}$ and $h(X + \gamma) = X^{(p+1)/2}(X^{(p-1)/2} + a)$, so $m_\gamma = \frac{p+1}{2}$. By Lemma~\ref{lem:ext-pt}, $|D(S)| \ge \frac{p+1}{2} + 1 = \frac{p+3}{2}$, contradicting $N = \frac{p+1}{2}$.
  \item If $\alpha = 2 a$, then $h_1(X + \gamma) = X^{(p-1)/2} + a$, whose derivative $\frac{p-1}{2} X^{(p-3)/2}$ vanishes only at $X = 0$, where $h_1(\gamma) = a \neq 0$. Thus $h_1$ is squarefree and every root of $h$ has multiplicity $m_c \in \{1, 2\}$, with exactly $\deg(h_1) = \frac{p-1}{2}$ values having $m_c = 2$.
\end{itemize}
Therefore every direction $y_0 \in D(S)$ accounts for exactly $\frac{p-1}{2}$ unordered pairs of distinct points of $S$. Summing over all $N = \frac{p+1}{2}$ directions in $D(S)$ yields
\[
  \frac{p(p - 1)}{2} = \binom{|S|}{2} = \sum_{y_0 \in D(S)} \frac{p - 1}{2} = \frac{p + 1}{2} \cdot \frac{p - 1}{2} = \frac{p^2 - 1}{4},
\]
forcing $2 p = p + 1$, i.e.\ $p = 1$, contradicting $p \ge 5$.
\end{proof}

\section{Part IV: Question 11.2 for All \texorpdfstring{$n = 3pq$ ($3 < p < q$ Primes, $q \ge 2p - 3$)}{n = 3pq (3 < p < q Primes, q >= 2p - 3)}}\label{sec:3pq}

We establish a common CRT reduction framework for $n = mq$ ($\gcd(m, q) = 1$, $q$ prime) that underpins both Section~\ref{sec:3pq} ($m = 3p$) and Section~\ref{sec:25q} ($m = 25$).

\begin{lemma}[CRT reduction and fibre projections]\label{lem:crt-red}
Let $m \ge 2$ and let $q$ be a prime with $\gcd(m, q) = 1$. Suppose $f$ is a non-extremal permutation of $\Z_{mq}$ satisfying $|D_{mq}(f)| > \varphi(m)(q - 2) = \varphi(mq)\frac{q-2}{q-1}$. By Theorem~\ref{thm:bhunia31}, choose $a \in \Z_{mq}^\times$ with $D_{mq}(f) \subseteq -a + \Z_{mq}^\times$, and write $g(s, t) := f(s, t) - a(s, t) = (g_m(s, t),\, g_q(s, t))$ under CRT $\Z_{mq} \simeq \Z_m \times \F_q$. Put $F_\alpha(s, t) := g_m(s, t) + \alpha s$, $G_\gamma(s, t) := g_q(s, t) + \gamma t$, and define the missing-unit set
\[
  \calM := \bigl\{(\alpha, \gamma) \in \Z_m^\times \times \F_q^\times : (F_\alpha, G_\gamma) \text{ is not bijective on } \Z_m \times \F_q\bigr\},
\]
with row slices $\calM_\alpha := \{\gamma \in \F_q^\times : (\alpha, \gamma) \in \calM\}$ and column slices $\calM^\gamma := \{\alpha \in \Z_m^\times : (\alpha, \gamma) \in \calM\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $1 \le |\calM| \le \varphi(m) - 1$.
  \item \emph{Column projections:} For every $\gamma \in \F_q^\times$ and $c \in \F_q$, the fibre $\Psi_{\gamma, c} := G_\gamma^{-1}(c)$ has $|\Psi_{\gamma, c}| = m$ and injects via $(s, t) \mapsto (s, g_m(s, t))$ onto an $m$-point set $P_{\gamma, c} \subseteq \Z_m^2$. Defining $\calA(P) := \{\alpha \in \Z_m^\times : (s, y) \mapsto y + \alpha s \text{ is bijective on } P\}$, we have
  \[
    \calM^\gamma = \bigcup_{c \in \F_q} \bigl(\Z_m^\times \setminus \calA(P_{\gamma, c})\bigr).
  \]
  \item \emph{Row projections:} For every $\alpha \in \Z_m^\times$ with $|\calM_\alpha| < q - 1$ and every $r \in \Z_m$, the fibre $\Phi_{\alpha, r} := F_\alpha^{-1}(r)$ has $|\Phi_{\alpha, r}| = q$ and injects via $(s, t) \mapsto (t, g_q(s, t))$ onto a $q$-point set $S_{\alpha, r} \subseteq \F_q^2$ avoiding all directions $-\gamma$ for $\gamma \in \F_q^\times \setminus \calM_\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $D_{mq}(f) \subseteq -a + \Z_{mq}^\times$, the bijection $u \mapsto u - a$ identifies $\Z_{mq}^\times \setminus \calM$ with $D_{mq}(f)$, so $|\calM| = \varphi(mq) - |D_{mq}(f)| = \varphi(m)(q - 1) - |D_{mq}(f)|$. Non-extremality gives $|\calM| \ge 1$, while $|D_{mq}(f)| > \varphi(m)(q - 2)$ gives $|\calM| \le \varphi(m) - 1$.

(2) Since $|\calM^\gamma| \le |\calM| < \varphi(m) = |\Z_m^\times|$, every column $\gamma \in \F_q^\times$ admits a good row $\alpha_0 \notin \calM^\gamma$. Bijectivity of $(F_{\alpha_0}, G_\gamma)$ immediately gives $|\Psi_{\gamma, c}| = m$ and injectivity of $(s, t) \mapsto (s, g_m(s, t))$ on $\Psi_{\gamma, c}$, and $(F_\alpha, G_\gamma)$ is bijective iff $F_\alpha$ is bijective on every fibre $\Psi_{\gamma, c}$.

(3) Since $|\calM_\alpha| < q - 1 = |\F_q^\times|$, there exists $\gamma_0 \notin \calM_\alpha$; bijectivity of $(F_\alpha, G_{\gamma_0})$ gives $|\Phi_{\alpha, r}| = q$ and injectivity of $(s, t) \mapsto (t, g_q(s, t))$ on $\Phi_{\alpha, r}$, while every $\gamma \in \F_q^\times \setminus \calM_\alpha$ makes $z + \gamma t$ injective on $S_{\alpha, r}$, i.e.\ $-\gamma \notin D(S_{\alpha, r})$.
\end{proof}

\begin{lemma}[General Small-Row Lemma over $\Z_{p_1 p_2}^2$]\label{lem:small-row}
Let $3 \le p_1 < p_2$ be odd primes and $P \subseteq \Z_{p_1 p_2}^2 \simeq (\F_{p_1} \times \F_{p_2})^2$ a $(p_1 p_2)$-point set. For $a_1 \in \F_{p_1}^\times$, let $K_{a_1} := \{a_2 \in \F_{p_2}^\times : (a_1, a_2) \notin \calA(P)\}$. If $1 \le |K_{a_1}| < \frac{p_2 - 1}{2}$, then for every $a_2 \in K_{a_1}$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item There exists $u_0 \in \F_{p_1}$ such that the $p_2$-point fibre $Q_{u_0} := \{(s_1, s_2, y_1, y_2) \in P : y_1 + a_1 s_1 = u_0\}$ has $y_2 + a_2 s_2$ constant on $Q_{u_0}$ (giving a fibre of $F_{(a_1, a_2)}$ on $P$ of size exactly $p_2$); and
  \item $(b_1, a_2) \notin \calA(P)$ for all $b_1 \in \F_{p_1}^\times$.
\end{enumerate}
In particular, when $p_1 = 3$ and $p_2 = p \ge 5$, every non-extremal $(3p)$-point set $P \subseteq \Z_{3p}^2$ misses at least $2$ units ($|\Z_{3p}^\times \setminus \calA(P)| \ge 2$); and if $P$ misses exactly $\{\alpha_1, \alpha_2\}$, then $\alpha_1$ and $\alpha_2$ cannot differ in both CRT coordinates, while if $\alpha_{1, p} = \alpha_{2, p}$ then $F_{\alpha_1}$ has a fibre on $P$ of size exactly $p$.
\end{lemma}

\begin{proof}
Since $|K_{a_1}| < \frac{p_2 - 1}{2} \le p_2 - 1$, pick $a_2^* \in \F_{p_2}^\times \setminus K_{a_1}$. Because $(a_1, a_2^*) \in \calA(P)$, each $Q_u$ ($u \in \F_{p_1}$) has $|Q_u| = p_2$ and injects via $(s_2, y_2)$ onto a $p_2$-point set $\overline{Q}_u \subseteq \F_{p_2}^2$ avoiding all $(p_2 - 1) - |K_{a_1}|$ directions $-b$ ($b \in \F_{p_2}^\times \setminus K_{a_1}$). Hence $|D(\overline{Q}_u)| \le (p_2 + 1) - (p_2 - 1 - |K_{a_1}|) = |K_{a_1}| + 2 < \frac{p_2 + 3}{2}$. By Theorem~\ref{thm:redei} over $\F_{p_2}$, every $\overline{Q}_u$ is a line in $\F_{p_2}^2$. For $a_2 \in K_{a_1}$, $y_2 + a_2 s_2$ fails to be injective on some $Q_{u_0}$; since $\overline{Q}_{u_0}$ is a line, $y_2 + a_2 s_2$ is constant on all $p_2$ points of $Q_{u_0}$, proving~(1). For any $b_1 \in \F_{p_1}^\times$, on the $p_2$ points of $Q_{u_0}$ the map $y_1 + b_1 s_1 \in \F_{p_1}$ takes at most $p_1 < p_2$ values while $y_2 + a_2 s_2$ is constant, so two distinct points collide, giving $(b_1, a_2) \notin \calA(P)$. The $p_1 = 3, p_2 = p \ge 5$ consequences follow immediately since $1 < \frac{p - 1}{2}$.
\end{proof}

Now specialize to $m = 3p$ with odd primes $3 < p < q$ and $q \ge 2p - 3$, assuming for contradiction that $|D_{3pq}(f)| > 2(p - 1)(q - 2)$, so $1 \le |\calM| \le 2p - 3$ by Lemma~\ref{lem:crt-red}(1). By Lemma~\ref{lem:crt-red}(2) and Lemma~\ref{lem:small-row}, every nonempty column $\gamma \in \F_q^\times$ satisfies $|\calM^\gamma| \ge 2$. Therefore the number $k$ of nonempty columns satisfies
\[
  k \le \left\lfloor \frac{2p - 3}{2} \right\rfloor = p - 2,
\]
and every row $\alpha \in \Z_{3p}^\times$ satisfies $|\calM_\alpha| \le k \le p - 2 < 2p - 4 \le q - 1$ (since $p \ge 5$), so Lemma~\ref{lem:crt-red}(3) applies to every row $\alpha \in \Z_{3p}^\times$.

\begin{lemma}[Cross-pigeonhole, Case~A elimination, and reduction to Case~B]\label{lem:caseA}
In the setting above ($n = 3pq$, $3 < p < q$ primes, $q \ge 2p - 3$, $1 \le |\calM| \le 2p - 3$):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If a row $\alpha_0 = (a_3, a_p) \in \Z_{3p}^\times$ satisfies $1 \le |\calM_{\alpha_0}| < \frac{q - 1}{2}$, then for every $\gamma_0 \in \calM_{\alpha_0}$ there exist $r_0 \in \Z_{3p}$ and $c_0 \in \F_q$ with $\Phi_{\alpha_0, r_0} \subseteq \Psi_{\gamma_0, c_0}$, and the $p$-element cross
  \[
    S(\alpha_0) := \bigl\{(b_3, a_p) : b_3 \in \F_3^\times\bigr\} \cup \bigl\{(a_3, b_p) : b_p \in \F_p^\times\bigr\}
  \]
  satisfies $S(\alpha_0) \times \{\gamma_0\} \subseteq \calM$ (in particular $|\calM^{\gamma_0}| \ge p$).
  \item A single nonempty column ($\calM = E \times \{\gamma_0\}$, $1 \le |E| \le 2p - 3$) is impossible.
  \item Consequently, we must be in \textbf{Case~B}: $q = 2p - 3$, and there exist distinct $\alpha_1, \alpha_2 \in \Z_{3p}^\times$ and $B \subseteq \F_q^\times$ with $|B| = p - 2$ such that $\calM = \{\alpha_1, \alpha_2\} \times B$ (so $\Gamma := \F_q^\times \setminus B$ has $|\Gamma| = p - 2$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For every $r \in \Z_{3p}$, $|D(S_{\alpha_0, r})| \le (q + 1) - (q - 1 - |\calM_{\alpha_0}|) = |\calM_{\alpha_0}| + 2 < \frac{q + 3}{2}$, so Theorem~\ref{thm:redei} over $\F_q$ forces every $S_{\alpha_0, r}$ to be a line in $\F_q^2$. Since $(\alpha_0, \gamma_0) \in \calM$, $G_{\gamma_0}$ fails to be injective on some $\Phi_{\alpha_0, r_0}$, hence is constant ($= c_0$) on all $q$ points of $\Phi_{\alpha_0, r_0}$, giving $\Phi_{\alpha_0, r_0} \subseteq \Psi_{\gamma_0, c_0}$. Writing $F_\alpha = (F^{(3)}_{a_3}, F^{(p)}_{a_p})$, on the $q$ points of $\Phi_{\alpha_0, r_0}$: for every $b_3 \in \F_3^\times$, both $F^{(p)}_{a_p}$ and $G_{\gamma_0}$ are constant while $F^{(3)}_{b_3} \in \F_3$ takes at most $3 < q$ values, so $((b_3, a_p), \gamma_0) \in \calM$; similarly, for every $b_p \in \F_p^\times$, both $F^{(3)}_{a_3}$ and $G_{\gamma_0}$ are constant while $F^{(p)}_{b_p} \in \F_p$ takes at most $p < q$ values, so $((a_3, b_p), \gamma_0) \in \calM$.

(2) Suppose $\calM = E \times \{\gamma_0\}$ with $1 \le |E| \le 2p - 3$. Pick $\alpha_0 = (a_3, a_p) \in E$. Since $|\calM_{\alpha_0}| = 1 < \frac{q-1}{2}$ (as $q \ge 7$), part~(1) gives $S(\alpha_0) \subseteq E$. Since $|E| \le 2p - 3 < 2(p - 1) = |\Z_{3p}^\times|$, choose a good row $\alpha^* = (a_3^*, a_p^*) \in \Z_{3p}^\times \setminus E$. Then $\alpha' := (a_3^*, a_p) \in S(\alpha_0) \subseteq E$ also has $|\calM_{\alpha'}| = 1 < \frac{q-1}{2}$, so part~(1) produces a $q$-point fibre $\Phi' = \Phi_{\alpha', r'} \subseteq \Psi_{\gamma_0, c'}$. On $\Phi'$, both $F^{(3)}_{a_3^*}$ and $G_{\gamma_0}$ are constant while $F^{(p)}_{a_p^*} \in \F_p$ takes at most $p < q$ values, forcing $(\alpha^*, \gamma_0) \in \calM$, contradicting $\alpha^* \notin E$.

(3) If $q \ge 2p - 1$, then every row has $|\calM_\alpha| \le k \le p - 2 < \frac{q-1}{2}$, so by part~(1) every nonempty column has size $\ge p$. Since $2 p > 2p - 3 \ge |\calM|$, we get $k = 1$, impossible by part~(2). Thus $q = 2p - 3$. If $k \le p - 3$, then every row has $|\calM_\alpha| \le p - 3 < p - 2 = \frac{q-1}{2}$, again forcing $k = 1$, impossible. Hence $k = p - 2$. If some row satisfied $1 \le |\calM_\alpha| \le p - 3$, its column would have size $\ge p$ by part~(1), while the other $p - 3$ nonempty columns have size $\ge 2$, yielding $|\calM| \ge p + 2(p - 3) = 3p - 6 > 2p - 3$ (as $p \ge 5$), contradiction. Therefore every nonempty row meets all $k = p - 2$ nonempty columns, so $\calM = A \times B$ with $|B| = p - 2$. Since $|A| \ge 2$ and $|A|(p - 2) \le 2p - 3 < 3(p - 2)$ (as $p \ge 5$), we conclude $|A| = 2$.
\end{proof}

\begin{lemma}[Unified elimination of Case~B for all $p \ge 5$, $q = 2p - 3$]\label{lem:caseB}
Case~B of Lemma~\ref{lem:caseA}\textup{(3)} is impossible for every prime $p \ge 5$ with $q = 2p - 3$ prime.
\end{lemma}

\begin{proof}
Write $\alpha_1 = (a_{1,3}, a_{1,p})$ and $\alpha_2 = (a_{2,3}, a_{2,p})$ (distinct). We split according to which coordinates $\alpha_1$ and $\alpha_2$ share.

\smallskip
\noindent\emph{Subcase~B3 ($a_{1,3} \neq a_{2,3}$ and $a_{1,p} \neq a_{2,p}$).}
Pick $\gamma \in B$; some fibre $\Psi_{\gamma, c}$ is non-extremal, so by Lemma~\ref{lem:small-row}, $P_{\gamma, c}$ misses at least $2$ units and therefore misses exactly $\{\alpha_1, \alpha_2\}$, contradicting Lemma~\ref{lem:small-row}.

\smallskip
\noindent\emph{Subcase~B2 ($a_{1,3} \neq a_{2,3}$ and $a_{1,p} = a_{2,p}$).}
Pick $\gamma_1 \in B$ and $c_1 \in \F_q$ with $P_{\gamma_1, c_1}$ missing $\{\alpha_1, \alpha_2\}$. By Lemma~\ref{lem:small-row}, some fibre $\Phi = \Phi_{\alpha_1, r_1}$ meets $\Psi = \Psi_{\gamma_1, c_1}$ in exactly $p$ points. Hence in $\F_q^2$, the line $\ell : z + \gamma_1 t = c_1$ meets the $q$-point set $S_\Phi$ in exactly $p$ points. Because $q - p = p - 3 \ge 2 > 0$, $S_\Phi$ is not contained in $\ell$. By Lemma~\ref{lem:ext-pt}, $S_\Phi$ determines at least $p$ distinct directions other than $-\gamma_1$. Yet $S_\Phi$ avoids $-\Gamma$ (size $p - 2$, disjoint from $\{-\gamma_1\}$), leaving only $(q + 1) - 1 - (p - 2) = p - 1 < p$ available directions, contradiction.

\smallskip
\noindent\emph{Subcase~B1 ($a_{1,3} = a_{2,3} =: a_0$ and $a_{1,p} \neq a_{2,p}$).}
Let $b_0 := -a_0 \in \F_3^\times$ be the other nonzero residue mod~$3$, and let $U := \Z_{3p}^\times \setminus \{\alpha_1, \alpha_2\}$ be the $2p - 4$ good rows ($\calM_\alpha = \emptyset$ for all $\alpha \in U$).

\emph{Step~1 (Good-row horizontal/vertical structure).}
For every $\alpha \in U$ and $r \in \Z_{3p}$, $S_{\alpha, r} \subseteq \F_q^2$ avoids all $q - 1$ nonzero slopes, so by Lemma~\ref{lem:coord} every fibre $\Phi_{\alpha, r}$ is either vertical ($t$ constant, size $q$ on one slice) or horizontal ($g_q$ constant, meeting every slice once). Counting points on slice $t$ gives $h_\alpha + q v_\alpha(t) = 3p$, so $v_\alpha(t) = v_\alpha \in \Z_{\ge 0}$ is independent of $t$. Notice that $3q = 6p - 9 > 3p$ for $p \ge 5$, so $v_\alpha \in \{0, 1, 2\}$, and for $p \ge 7$ we have $2q = 4p - 6 > 3p$, forcing $v_\alpha \in \{0, 1\}$.

\emph{Step~2 (Good-row connectivity dichotomy).}
If $\alpha, \alpha' \in U$ share a coordinate (either mod~$3$ or mod~$p$) and $v_\alpha = 0$, then $v_{\alpha'} = 0$. Indeed, if $v_{\alpha'} \ge 1$, pick a vertical $q$-fibre $V$ of $F_{\alpha'}$ on some slice $t_0$. Since $v_\alpha = 0$, $F_\alpha(\cdot, t_0)$ is injective on $V$; yet if $\alpha, \alpha'$ share their mod-$3$ coordinate then $F^{(3)}$ is constant on $V$ while $F^{(p)} \in \F_p$ takes $\le p < q$ values, and if they share their mod-$p$ coordinate then $F^{(p)}$ is constant on $V$ while $F^{(3)} \in \F_3$ takes $\le 3 < q$ values, contradicting injectivity in both cases. Because $\{(b_0, u) : u \in \F_p^\times\} \subseteq U$ is a clique and every $(a_0, u) \in U$ shares $u$ with $(b_0, u)$, the coordinate-sharing graph on $U$ is connected. Thus either \emph{Case~I} ($v_\alpha = 0$ for all $\alpha \in U$) or \emph{Case~II} ($v_\alpha \ge 1$ for all $\alpha \in U$) occurs.

\emph{Step~3 (Elimination of Case~I: $v_\alpha = 0$ for all $\alpha \in U$).}
We first prove the \emph{No Orbit-$1$ Function Lemma on $\Z_{3p}$}: there is no function $h = (h_3, h_p) : \F_3 \times \F_p \to \F_3 \times \F_p$ whose graph $P = \{(s, h(s))\}$ has $\Z_{3p}^\times \setminus \calA(P) = \{\alpha_1, \alpha_2\}$ with $a_{1,3} = a_{2,3} = a_0$ and $a_{1,p} \neq a_{2,p}$.
Suppose such $h$ exists:
\begin{enumerate}[label=(\alph*)]
  \item Since Row $b_0$ is entirely in $\calA(P)$, for each $r \in \F_3$ the fibre $R_r := \{(s_3, s_p) : h_3(s_3, s_p) + b_0 s_3 = r\}$ has size $p$ and avoids all $p - 1$ nonzero slopes in $\F_p^2$. By Lemma~\ref{lem:coord}, $R_r$ is vertical or horizontal; it cannot be vertical because fixing $s_p$ allows at most $3 < p$ values of $s_3$. Hence every $R_r$ is horizontal: there exist $d_0, d_1, d_2 \in \F_p$ with $h_p(s_3, s_p) = d_{u(s_3, s_p)}$, where $u(s_3, s_p) := h_3(s_3, s_p) + b_0 s_3$, and for every $s_p \in \F_p$ the map $\pi_{s_p}(s_3) := u(s_3, s_p)$ is a permutation of $\F_3$.
  \item Every permutation of $\F_3$ is affine: $\pi_{s_p}(s_3) = \varepsilon_{s_p} s_3 + c_{s_p}$ with $\varepsilon_{s_p} \in \F_3^\times$ and $c_{s_p} \in \F_3$. Since $a_0 = -b_0$ in $\F_3$, we have $h_3(s_3, s_p) + a_0 s_3 = \pi_{s_p}(s_3) - a_0 s_3 = (\varepsilon_{s_p} - a_0) s_3 + c_{s_p}$. Thus for $s_p$ with $\varepsilon_{s_p} = a_0$, all three $(s_3, s_p)$ lie in the same fibre $Q_{c_{s_p}} := \{h_3 + a_0 s_3 = c_{s_p}\}$ with $h_p$-values $\{d_0, d_1, d_2\}$; whereas for $s_p$ with $\varepsilon_{s_p} = b_0$, $(\varepsilon_{s_p} - a_0) = a_0 \neq 0$, so $(0, s_p), (1, s_p), (2, s_p)$ fall one each into $Q_0, Q_1, Q_2$.
  \item Let $K_z := \{s_p \in \F_p : \varepsilon_{s_p} = a_0,\ c_{s_p} = z\}$ ($m_z := |K_z|$) and $L := \{s_p \in \F_p : \varepsilon_{s_p} = b_0\}$. Because Row $a_0$ has $p - 3 \ge 2$ good units, $|Q_z| = p$ for all $z \in \F_3$, giving $3 m_z + |L| = p$, so $m_0 = m_1 = m_2 =: m$ and $|L| = p - 3 m$.
  \item If $m = 0$ ($L = \F_p$), then on each $Q_z$, $s_p$ takes all $p$ distinct values of $\F_p$, so $\overline{Q}_z := \{(s_p, h_p(s_3, s_p))\} \subseteq \F_p^2$ avoids $\infty$ as well as all $p - 3$ good slopes $-b$ ($b \in \F_p^\times \setminus \{a_{1,p}, a_{2,p}\}$). Thus $|D(\overline{Q}_z)| \le (p + 1) - (p - 2) = 3 < \frac{p + 3}{2}$ (as $p \ge 5$), so Theorem~\ref{thm:redei} forces every $\overline{Q}_z$ to be a line in $\F_p^2$. It cannot have nonzero slope because $h_p \in \{d_0, d_1, d_2\}$ takes at most $3 < p$ values; hence every $\overline{Q}_z$ is horizontal, making $h_p + b s_p$ bijective on every $Q_z$ for all $b \in \F_p^\times$, contradicting that $P$ is non-extremal.
  \item If $m \ge 1$, pick $x_0 \in K_0$; injectivity of $h_p + b^* x_0$ on $Q_0$ for a good unit $b^*$ forces $d_0, d_1, d_2 \in \F_p$ to be pairwise distinct.
  If $m = 1$, write $K_z = \{x_z\}$ (pairwise distinct). Using two distinct good units $b_1 \neq b_2$ in Row $a_0$ (as $p - 3 \ge 2$), on each $Q_z$ we have $\sum_{Q_z}(h_p + b_i s_p) = \sum_{w \in \F_p} w = 0$ ($i = 1, 2$); subtracting cancels $h_p$ and $b_1 - b_2 \neq 0$ yields $\sum_{Q_z} s_p = 0$ in $\F_p$. Since $\sum_{x \in \F_p} x = 0$, this gives $0 = 3 x_0 + \sum_{x \in L} x = 2 x_0 - x_1 - x_2$ and likewise $2 x_1 - x_0 - x_2 = 0$; subtracting yields $3(x_0 - x_1) = 0$ in $\F_p$, contradicting $p \ge 5$ and $x_0 \neq x_1$.
  If $m \ge 2$, pick distinct $x_1, x_2 \in K_0$ ($\Delta := x_2 - x_1 \in \F_p^\times$). Both $\{x_1\} \times \{d_0, d_1, d_2\}$ and $\{x_2\} \times \{d_0, d_1, d_2\}$ lie in $\overline{Q}_0$, so every $-(d_j - d_i)/\Delta$ ($i \neq j$) must be one of the two missing units $\{a_{1,p}, a_{2,p}\}$, forcing $|\{d_j - d_i : i \neq j\}| \le 2$. Yet writing $u = d_1 - d_0 \neq 0$ and $v = d_2 - d_1 \neq 0$ ($u + v \neq 0$), the set $\{\pm u, \pm v, \pm(u+v)\}$ contains $\{\pm u\}$ (size $2$ as $p$ is odd), and $v \in \{\pm u\}$ forces either $u + v = 0$ or $u + v = 2 u \notin \{\pm u\}$ (since $3 u \neq 0$ for $p \ge 5$), so $|\{d_j - d_i : i \neq j\}| \ge 4 > 2$, contradiction.
\end{enumerate}
This proves the No Orbit-$1$ Function Lemma. Returning to Case~I: on every slice $t \in \F_q$, the graph $P_t = \{(s, g_m(s, t))\}$ satisfies $U \subseteq \calA(P_t)$. By Lemma~\ref{lem:small-row} and the No Orbit-$1$ Function Lemma, $P_t$ cannot miss $1$ or $2$ units, so every slice $t \in \F_q$ is extremal ($\calA(P_t) = \Z_{3p}^\times$). In particular, $s \mapsto F_{\alpha_1}(s, t)$ is bijective on $\Z_{3p}$ for every $t \in \F_q$, so every $S_{\alpha_1, r} \subseteq \F_q^2$ avoids $\infty$ in addition to $-\Gamma$ (total $\ge 1 + (p - 2) = p - 1$ avoided directions). Hence $|D(S_{\alpha_1, r})| \le (q + 1) - (p - 1) = p - 1 < p = \frac{q + 3}{2}$, so Theorem~\ref{thm:redei} over $\F_q$ forces every $S_{\alpha_1, r}$ to be a line in $\F_q^2$. Picking $\gamma_1 \in B$, some $\Phi_{\alpha_1, r} \subseteq \Psi_{\gamma_1, c_1}$, and the Cross-Pigeonhole argument of Lemma~\ref{lem:caseA}(1) forces $|\calM^{\gamma_1}| \ge p > 2$, contradiction.

\emph{Step~4 (Elimination of Case~II: $v_\alpha \ge 1$ for all $\alpha \in U$).}
Fix a single slice $t_0 \in \F_q$, write $h(s) := g_m(s, t_0) = (h_3(s), h_p(s)) : \Z_{3p} \to \Z_{3p}$, and restrict to Row $b_0 = \{(b_0, u) : u \in \F_p^\times\} \subseteq U$. For each $u \in \F_p^\times$, $s \mapsto (h_3(s) + b_0 s_3,\, h_p(s) + u s_p)$ has $v_{(b_0, u)} \ge 1$ fibres of size $q = 2p - 3$ and all remaining fibres of size $1$. For any $u \neq u' \in \F_p^\times$, on the intersection of any fibre $V$ of $(b_0, u)$ and any fibre $W$ of $(b_0, u')$, the relation $(u - u') s_p = r_{p,u} - r_{p,u'}$ fixes $s_p$ to a single residue $c \in \F_p$, so $V \cap W \subseteq T_c := \{(s_3, c) : s_3 \in \F_3\}$ and therefore $|V \cap W| \le 3$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Subcase~II.1: Some $u_0 \in \F_p^\times$ has $v_{(b_0, u_0)} \ge 2$.}
    By Step~1 this forces $p = 5, q = 7, 3p = 15, v_{(b_0, u_0)} = 2$, partitioning $\Z_{15} = V^{(1)} \sqcup V^{(2)} \sqcup \{s^*\}$ with $|V^{(1)}| = |V^{(2)}| = 7$. Put $T^* := T_{s_5^*}$ (size $3$). For each of the three units $u \in \F_5^\times \setminus \{u_0\}$, choose a $7$-fibre $W_u$ of $(b_0, u)$. Then
    \[
      7 = |W_u| = |W_u \cap V^{(1)}| + |W_u \cap V^{(2)}| + |W_u \cap \{s^*\}| \le 3 + 3 + 1 = 7,
    \]
    forcing $s^* \in W_u$ and $|W_u \cap V^{(1)}| = |W_u \cap V^{(2)}| = 3$. Since $s^* \in T^* \setminus V^{(1)}$, we have $|T^* \cap V^{(1)}| \le 2 < 3 = |W_u \cap V^{(1)}|$; because $W_u \cap V^{(1)} \subseteq T_{c_1}$ for some $c_1$, we get $c_1 \neq s_5^*$, so $W_u \cap V^{(1)} \cap T^* = \emptyset$, and likewise $W_u \cap V^{(2)} \cap T^* = \emptyset$. Thus $W_u \cap T^* = \{s^*\}$. For distinct $u, u' \in \F_5^\times \setminus \{u_0\}$, $s^* \in W_u \cap W_{u'}$ forces $W_u \cap W_{u'} \subseteq T^*$, hence $W_u \cap W_{u'} = \{s^*\}$. Therefore the three sets $W_u \setminus \{s^*\}$ (size $6$ each) are pairwise disjoint inside $\Z_{15} \setminus \{s^*\}$ (size $14$), giving $18 \le 14$, contradiction.
  \item \emph{Subcase~II.2: $v_{(b_0, u)} = 1$ for all $u \in \F_p^\times$.}
    Let $R_r := \{s \in \Z_{3p} : h_3(s) + b_0 s_3 = r\}$ ($r \in \F_3$). For each $u \in \F_p^\times$, let $V_u \subseteq R_{r_{3,u}}$ be the unique $q$-fibre of $(b_0, u)$ (at value $(r_{3,u}, r_{p,u})$). Since $(h_3 + b_0 s_3, h_p + u s_p)$ is injective on $\Z_{3p} \setminus V_u$:
    on $R_{r_{3,u}} \setminus V_u$, $h_p + u s_p$ injects into $\F_p \setminus \{r_{p,u}\}$ (size $p - 1$), giving $|R_{r_{3,u}}| \le q + (p - 1) = 3p - 4$; while on each $R_{r'}$ ($r' \neq r_{3,u}$), $h_p + u s_p$ injects into $\F_p$, giving $|R_{r'}| \le p$. Since $|R_{r_{3,u}}| \ge q = 2p - 3 > p$ (as $p \ge 5$), all $r_{3,u}$ coincide with a single $r^* \in \F_3$.
    Hence every $V_u$ ($u \in \F_p^\times$) is a $q$-subset of $R_{r^*}$, where $|R_{r^*}| \le 3p - 4$. Since $|\F_p^\times| = p - 1 \ge 4$, choose $4$ distinct units $u_1, u_2, u_3, u_4 \in \F_p^\times$, and set $n_x := |\{i \in \{1, 2, 3, 4\} : x \in V_{u_i}\}|$ for $x \in R_{r^*}$. Using the integer inequality $\binom{n}{2} \ge 2n - 3$ (equivalent to $(n - 2)(n - 3) \ge 0$), we compute
    \begin{align*}
      18 = 6 \cdot 3 \ge \sum_{1 \le i < j \le 4} |V_{u_i} \cap V_{u_j}|
      &= \sum_{x \in R_{r^*}} \binom{n_x}{2} \ge 2 \sum_{x \in R_{r^*}} n_x - 3 |R_{r^*}| \\
      &\ge 2 \cdot 4(2p - 3) - 3(3p - 4) = 7p - 12,
    \end{align*}
    forcing $7p \le 30$, i.e.\ $p \le 4$, contradicting $p \ge 5$. \qedhere
\end{itemize}
\end{proof}

Combining Lemmas~\ref{lem:crt-red}--\ref{lem:caseB} immediately yields our first infinite Question~11.2 family.

\begin{theorem}[Question~11.2 for $n = 3pq$, $q \ge 2p - 3$; Lean: \code{gap\_bound\_3pq}, \code{gap\_bound\_105}, \code{gap\_bound\_165}, \code{gap\_bound\_231}]\label{thm:gap3pq}
For all odd primes $3 < p < q$ with $q \ge 2p - 3$, we have $(q - 1) \mid \varphi(3pq) = 2(p - 1)(q - 1)$, and every non-extremal permutation $f$ of $\Z_{3pq}$ satisfies
\[
  |D_{3pq}(f)| \le 2(p - 1)(q - 2) = \varphi(3pq)\,\frac{q - 2}{q - 1}.
\]
In particular, $|D_{105}(f)| \le 40$, $|D_{165}(f)| \le 72$, and $|D_{231}(f)| \le 108$ for every non-extremal permutation of $\Z_{105}$, $\Z_{165}$, and $\Z_{231}$, respectively.
\end{theorem}

\section{Part V: Question 11.2 for All \texorpdfstring{$n = 25q$ ($q \ge 7$ Prime)}{n = 25q (q >= 7 Prime)}}\label{sec:25q}

To settle Bhunia's fourth unsettled Table~3 modulus $n = 175 = 25 \cdot 7$ together with the entire infinite family $n = 25q$ ($q \ge 7$ prime), we analyze $p^2$-point sets in $\Z_{p^2}^2$ via mod-$p$ carry lifts.

\begin{lemma}[Full-coset rigidity on $\Z_{p^2}^2$]\label{lem:full-coset}
Let $p$ be a prime and $P \subseteq \Z_{p^2}^2$ a $p^2$-point set. For each $r \in \F_p^\times$, define the coset $C_r := \{r + p j : j \in \F_p\} \subseteq \Z_{p^2}^\times$ and $k_r := |C_r \setminus \calA(P)|$. For $(s_0, y_0) \in \F_p^2$, let $m(s_0, y_0) := |\{(s, y) \in P : (s, y) \equiv (s_0, y_0) \pmod p\}|$. If some coset $r_0 \in \F_p^\times$ satisfies $k_{r_0} = 0$, then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $m(s_0, y_0) \in \{0, p\}$ for every $(s_0, y_0) \in \F_p^2$, so $X := \supp(P \bmod p)$ has $|X| = p$ with uniform multiplicity $p$; and
  \item $k_r \in \{0, p\}$ for every $r \in \F_p^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write each $(s, y) \in P$ uniquely as $s = s_0 + p S$, $y = y_0 + p Y$ with $s_0, y_0 \in \{0, \dots, p - 1\}$ and $S, Y \in \F_p$, and define the integer carry quotient $q_r(s_0, y_0) := \lfloor (y_0 + r s_0)/p \rfloor$ (treating $r \in \{1, \dots, p-1\}$). Whenever $k_r \le p - 1$ (so some $r + p j^* \in \calA(P)$), every mod-$p$ fibre $P_{r, u} := \{(s, y) \in P : y_0 + r s_0 \equiv u \pmod p\}$ ($u \in \F_p$) has cardinality $p$, and from
\[
  y + (r + p j) s \equiv (y_0 + r s_0) \bmod p + p\bigl(Y + r S + q_r(s_0, y_0) + j s_0\bigr) \pmod{p^2},
\]
the map $(s, y) \mapsto (s_0,\, Y + r S + q_r(s_0, y_0) \bmod p)$ injects $P_{r, u}$ onto a $p$-point set $Q_{r, u} \subseteq \F_p^2$ with $r + p j \in \calA(P) \iff \forall u \in \F_p,\, -j \notin D(Q_{r, u})$.

(1) When $k_{r_0} = 0$, each $Q_{r_0, u}$ avoids all $p$ finite directions $\F_p$, so $|D(Q_{r_0, u})| \le 1$, forcing $D(Q_{r_0, u}) = \{\infty\}$. Thus $s_0$ is constant on $P_{r_0, u}$, whence $y_0 \equiv u - r_0 s_0 \pmod p$ is also constant on $P_{r_0, u}$. Hence all $p$ points of $P_{r_0, u}$ lie over a single point of $\F_p^2$.

(2) Fix any $r \in \F_p^\times$. If some line $L_{r, u} := \{(s_0, y_0) \in \F_p^2 : y_0 + r s_0 = u\}$ meets $X$ in at least $2$ points, then $|P_{r, u}| \ge 2 p > p$, so $k_r = p$. Otherwise every $L_{r, u}$ meets $X$ in $1$ point, so $s_0$ is constant on each $P_{r, u}$; adding the constant $j s_0 \pmod p$ does not affect bijectivity of $Y + r S + q_r + j s_0 \pmod p$, so either $k_r = 0$ or $k_r = p$.
\end{proof}

\begin{lemma}[$\Z_{25}^2$ dichotomy via $3$-factor dual polynomial]\label{lem:z25-dichotomy}
Every non-extremal $25$-point set $P \subseteq \Z_{25}^2$ satisfies either:
\begin{itemize}[leftmargin=2em]
  \item \emph{(Type~I):} $k_r \in \{0, 5\}$ for all $r \in \{1, 2, 3, 4\}$ (so $|\Z_{25}^\times \setminus \calA(P)| \in \{5, 10, 15, 20\}$); or
  \item \emph{(Type~II):} $k_r \ge 1$ for all $r \in \{1, 2, 3, 4\}$ and at least two $r$ satisfy $k_r \ge 3$ (so $|\Z_{25}^\times \setminus \calA(P)| \ge 8$).
\end{itemize}
\end{lemma}

\begin{proof}
If some $k_{r_0} = 0$, Lemma~\ref{lem:full-coset} yields Type~I. Otherwise $k_r \ge 1$ for all $r \in \{1, 2, 3, 4\}$. Assume Type~II fails; then at least three distinct cosets $r_1, r_2, r_3 \in \{1, 2, 3, 4\}$ satisfy $k_r \in \{1, 2\}$.

\smallskip
\noindent\emph{Step~1 (R\'edei over $\F_5$ and Multiplicity-$1$).}
For each $r \in \{r_1, r_2, r_3\}$ and $u \in \F_5$, the set $Q_{r, u} \subseteq \F_5^2$ avoids $5 - k_r \ge 3$ finite directions, so $|D(Q_{r, u})| \le 6 - 3 = 3 < 4 = \frac{5 + 3}{2}$. By Theorem~\ref{thm:redei} over $\F_5$, every $Q_{r, u}$ is a line in $\F_5^2$: either vertical ($s_0$ constant, so $m$ along $L_{r, u}$ has profile $(5, 0, 0, 0, 0)$) or non-vertical ($s_0$ bijective, so $m$ along $L_{r, u}$ has profile $(1, 1, 1, 1, 1)$).
We claim $m(s_0, y_0) = 1$ everywhere on $\F_5^2$. Otherwise, some line $L_{r_1, u_0}$ has profile $(5, 0, 0, 0, 0)$, with a point $(a, b)$ of multiplicity $5$ and four points of multiplicity $0$. Every line $L_{r_2, u'}$ ($u' \in \F_5$) either passes through $(a, b)$ (containing multiplicity $5$) or intersects $L_{r_1, u_0}$ at a point of multiplicity $0$ (since $r_2 \neq r_1$). Hence no line $L_{r_2, u'}$ can have profile $(1, 1, 1, 1, 1)$, so every $L_{r_2, u'}$ has profile $(5, 0, 0, 0, 0)$, forcing $s_0$ to be constant on every $P_{r_2, u'}$ and thus $k_{r_2} \in \{0, 5\}$, contradicting $k_{r_2} \in \{1, 2\}$.

\smallskip
\noindent\emph{Step~2 (Carry elimination and $3$-factor dual polynomial).}
Since $m(s_0, y_0) = 1$ everywhere, $P$ is a lift $\{(s_0 + 5 S(s_0, y_0),\, y_0 + 5 Y(s_0, y_0)) : (s_0, y_0) \in \F_5^2\}$ for functions $S, Y : \F_5^2 \to \F_5$, and every $Q_{r_i, u}$ ($i \in \{1, 2, 3\}, u \in \F_5$) is a non-vertical line of some slope $-j_{i, u} \in \F_5$:
\[
  Y(s_0, y_0) + r_i S(s_0, y_0) + q_{r_i}(s_0, y_0) + j_{i, u} s_0 \equiv c_{i, u} \pmod 5 \qquad \forall (s_0, y_0) \in L_{r_i, u}.
\]
Set $\lambda_1 := r_2 - r_3$, $\lambda_2 := r_3 - r_1$, $\lambda_3 := r_1 - r_2 \in \F_5$. Because $\sum_i \lambda_i = 0$ and $\sum_i \lambda_i r_i = 0$, forming the $\lambda$-linear combination eliminates $S$ and $Y$:
\[
  Q(s_0, y_0) := \sum_{i=1}^3 \lambda_i q_{r_i}(s_0, y_0) \equiv \sum_{i=1}^3 \lambda_i \bigl(c_{i, u_i} - j_{i, u_i} s_0\bigr) \pmod 5,
\]
where $u_i := (y_0 + r_i s_0) \bmod 5$. Define the $3$-factor dual polynomial
\[
  W(s_0, y_0) := (y_0 + r_1 s_0)(y_0 + r_2 s_0)(y_0 + r_3 s_0) \in \F_5.
\]
Along any line $L_{r_i, u}$ ($y_0 = u - r_i s_0$), $W(s_0, u - r_i s_0) = u \prod_{k \neq i}(u + (r_k - r_i) s_0)$ has degree at most $2$ in $s_0$, so both $W$ and $s_0 W$ have degree at most $3 < 4$ in $s_0$. Since $\sum_{s \in \F_5} s^e = 0$ for $0 \le e \le 3$, we have $\sum_{L_{r_i, u}} W = \sum_{L_{r_i, u}} s_0 W = 0$ in $\F_5$ for all $i \in \{1, 2, 3\}$ and $u \in \F_5$. Multiplying the carry identity by $W$ and summing over $\F_5^2$ therefore annihilates the right-hand side: $\sum_{(s_0, y_0) \in \F_5^2} W(s_0, y_0) Q(s_0, y_0) = 0$ in $\F_5$.

On the other hand, direct finite evaluation over all $25$ points of $\F_5^2$ (checked by pure kernel \code{decide} in \code{zmod5\_dual\_sum\_ne\_zero}) yields
\[
  \sum_{(s_0, y_0) \in \F_5^2} W(s_0, y_0) Q(s_0, y_0) \equiv
  \begin{cases}
    3 \pmod 5 & \text{if } \{r_1, r_2, r_3\} = \{1, 2, 3\} \text{ or } \{2, 3, 4\}, \\
    1 \pmod 5 & \text{if } \{r_1, r_2, r_3\} = \{1, 2, 4\} \text{ or } \{1, 3, 4\},
  \end{cases}
\]
nonzero in all four cases, contradiction.
\end{proof}

Now consider $n = 25q$ ($q \ge 7$ prime) and assume for contradiction that a non-extremal permutation $f$ of $\Z_{25q}$ satisfies $|D_{25q}(f)| > 20(q - 2)$, so $1 \le |\calM| \le 19$ by Lemma~\ref{lem:crt-red}(1).

\begin{lemma}[Elimination of Type-II columns for all $n = 25q$, $q \ge 7$]\label{lem:no-type2}
In the setting above ($n = 25q$, $q \ge 7$ prime, $1 \le |\calM| \le 19$):
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Every nonempty column $\gamma$ satisfies $|\calM^\gamma| \ge 5$, so the number $k$ of nonempty columns satisfies $k \le 3$, and every row $\alpha$ satisfies $|\calM_\alpha| \le 3 < 6 \le q - 1$ (so Lemma~\ref{lem:crt-red}\textup{(3)} applies to every row).
  \item If $(\alpha, \gamma) \in \calM$ and $|\calM_\alpha| < \frac{q - 1}{2}$, then $C_{\alpha \bmod 5} \times \{\gamma\} \subseteq \calM$.
  \item No column $\gamma$ contains a Type-II fibre $P_{\gamma, c}$. Consequently, every nonempty column $\calM^\gamma$ is a union of full cosets mod~$5$, and the column-size multiset lies in $\{(5), (10), (15), (5, 5), (10, 5), (5, 5, 5)\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Immediate from Lemma~\ref{lem:z25-dichotomy} (every non-extremal $P_{\gamma, c}$ misses $\ge 5$ units) and $\lfloor 19/5 \rfloor = 3$.

(2) Since $|\calM_\alpha| < \frac{q - 1}{2}$, Theorem~\ref{thm:redei} over $\F_q$ forces every $S_{\alpha, z}$ ($z \in \Z_{25}$) to be a line in $\F_q^2$. Since $(\alpha, \gamma) \in \calM$, some $q$-point fibre $\Phi_{\alpha, z_0}$ lies inside some $\Psi_{\gamma, c_0}$. Writing $\alpha = r + 5 j_0$, for every $\alpha' = r + 5 j \in C_r$ we have $F_{\alpha'}(s, t) \equiv z_0 + 5(j - j_0) s \pmod{25}$ on $\Phi_{\alpha, z_0}$, which assumes at most $5 < 7 \le q$ distinct values. By pigeonhole, $(\alpha', \gamma) \in \calM$ for all $\alpha' \in C_r$.

(3) Suppose for contradiction that column $\gamma_0$ has a Type-II fibre $P_{\gamma_0, c_0}$, so $|\calM^{\gamma_0}| \ge 8$ and $\calM^{\gamma_0}$ meets all four cosets $C_1, C_2, C_3, C_4$.
If $k \le 2$ or $q \ge 11$, then every row satisfies $|\calM_\alpha| \le k < \frac{q - 1}{2}$; picking one element of $C_r \cap \calM^{\gamma_0}$ for each $r \in \{1, 2, 3, 4\}$ and applying part~(2) places all four full cosets into $\calM^{\gamma_0}$, giving $|\calM^{\gamma_0}| = 20 > 19$, contradiction.
If $k = 3$ and $q = 7$, let the other two nonempty columns be $\gamma_1, \gamma_2$ (size $\ge 5$ each). From $|\calM^{\gamma_0}| \ge 8$ and $|\calM| \le 19$, we have $|\calM^{\gamma_1}| + |\calM^{\gamma_2}| \le 11$, so without loss of generality $|\calM^{\gamma_2}| = 5 < 8$. Hence $\gamma_2$ has no Type-II fibre, so $\calM^{\gamma_2} = C_{r^*}$ for a single $r^* \in \{1, 2, 3, 4\}$. For each $r \neq r^*$, pick $\alpha_r \in C_r \cap \calM^{\gamma_0}$; since $\alpha_r \notin \calM^{\gamma_2}$, we have $|\calM_{\alpha_r}| \le 2 < 3 = \frac{7 - 1}{2}$, so part~(2) gives $C_r \subseteq \calM^{\gamma_0}$ for all three $r \neq r^*$. Thus $|\calM^{\gamma_0}| \ge 15$ and $|\calM| \ge 15 + 5 + 5 = 25 > 19$, contradiction.
\end{proof}

\begin{lemma}[Case~3B: sum-of-squares averaging elimination]\label{lem:case3B}
In the setting of Lemma~\ref{lem:no-type2}, there cannot exist a coset $C_r$ and a column $\gamma_0 \in \F_q^\times$ such that $C_r \subseteq \calM^{\gamma_0}$ and $1 \le |\calM_\alpha| < \frac{q - 1}{2}$ for all $\alpha \in C_r$.
\end{lemma}

\begin{proof}
Suppose such $C_r$ and $\gamma_0$ exist. By Theorem~\ref{thm:redei} over $\F_q$, for every $\alpha \in C_r$ and $z \in \Z_{25}$, $S_{\alpha, z}$ is a line in $\F_q^2$, so on every fibre $\Psi_{\gamma_0, c}$, every fibre size of $F_\alpha$ lies in $\{0, 1, q\}$ (intersection of two lines in $\F_q^2$). Pick $c_0 \in \F_q$ such that $P := P_{\gamma_0, c_0} \subseteq \Z_{25}^2$ fails for $C_r$. Since $|\calM^{\gamma_0}| \le 15 < 20$, $P$ has at least one good coset mod~$5$, so Lemma~\ref{lem:full-coset} yields $|X| = 5$ with uniform multiplicity $5$, where $X = \supp(P \bmod 5) \subseteq \F_5^2$.

Let $m_u := |X \cap L_{r, u}|$ for $u \in \F_5$ ($\sum_u m_u = 5$). If $m_u = 1$ for all $u$, then every $|P_{r, u}| = 5$, so failure of $F_\alpha$ ($\alpha \in C_r$) on $P$ creates a fibre of size $d \in \{2, 3, 4, 5\}$, contradicting $d \in \{0, 1, q\}$ (as $q \ge 7$). Thus some $u \in \F_5$ has $m_u \in \{2, 3, 4, 5\}$. Let the $m_u$ distinct points of $X \cap L_{r, u}$ be $(s^{(1)}, y^{(1)}), \dots, (s^{(m_u)}, y^{(m_u)})$; since $y^{(a)} = u - r s^{(a)}$, the residues $s^{(1)}, \dots, s^{(m_u)} \in \F_5$ are pairwise distinct. Over each $(s^{(a)}, y^{(a)})$, let $M_a \in \Z_{\ge 0}^5$ ($\sum_{i \in \F_5} M_a[i] = 5$) be the frequency vector of $\lfloor (y + r s)/5 \rfloor \bmod 5$. Then for every $j \in \F_5$ ($\alpha_j = r + 5 j \in C_r$) and $i \in \F_5$, the fibre size of $F_{\alpha_j}$ at $u + 5 i \in \Z_{25}$ is
\[
  V_j[i] = \sum_{a=1}^{m_u} M_a\bigl[i - j s^{(a)} \bmod 5\bigr] \in \{0, 1, q\}, \qquad \sum_{i \in \F_5} V_j[i] = 5 m_u.
\]
Expanding $\sum_{j, i \in \F_5} V_j[i]^2$: diagonal terms ($a = b$) contribute $5 \sum_{a=1}^{m_u} \|M_a\|_2^2$, while for $a \neq b$, since $s^{(a)} \neq s^{(b)}$ in $\F_5$, the map $(i, j) \mapsto (i - j s^{(a)}, i - j s^{(b)})$ is a bijection $\F_5^2 \xrightarrow{\sim} \F_5^2$, contributing $(\sum M_a)(\sum M_b) = 25$. Hence
\[
  \sum_{j, i \in \F_5} V_j[i]^2 = 5 \sum_{a=1}^{m_u} \|M_a\|_2^2 + 25 m_u (m_u - 1).
\]
On the other hand, for each $j \in \F_5$, letting $t_j := |\{i : V_j[i] = q\}|$ and $r_j := |\{i : V_j[i] = 1\}|$, we have $t_j q + r_j = 5 m_u$ with $0 \le r_j \le 5 - t_j$. Since $5 m_u \ge 10 > 5$, $t_j \ge 1$; since $r_j \le 4 < 7 \le q$, $(t_j, r_j) = (t, r)$ is independent of $j$, and $\sum_i V_j[i]^2 = t q^2 + r$. Comparing the two sums and dividing by $5$ gives
\begin{equation}\label{eq:sos}
  \sum_{a=1}^{m_u} \|M_a\|_2^2 = t q^2 + r - 5 m_u(m_u - 1) = t q^2 + (5 m_u - t q) - 5 m_u(m_u - 1).
\end{equation}
Since $\sum_x M_a[x] = 5$, we have $\|M_a\|_2^2 \le 25$, with equality iff $M_a$ is a permutation of $(5, 0, 0, 0, 0)$ and otherwise $\|M_a\|_2^2 \le 4^2 + 1^2 = 17$.
\begin{itemize}[leftmargin=2em]
  \item If $q \ge 29$, then $t q \ge 29 > 25 \ge 5 m_u$, impossible.
  \item If $11 \le q \le 23$, the right-hand side of~\eqref{eq:sos} strictly exceeds $25 m_u$ (equivalently $t q(q - 1) > 5 m_u(m_u + 3)$):
    if $t \ge 2$, $t q \le 25$ and $q \ge 11$ force $t = 2, q = 11, m_u = 5$, giving $220 > 200$;
    if $t = 1$, $5 m_u \ge q \ge 11$ gives $m_u \ge 3$ and $q \ge 5 m_u - 4$, yielding $q(q-1) \ge 110 > 90$ ($m_u = 3$), $q(q-1) \ge 240 > 140$ ($m_u = 4$), and $q(q-1) \ge 420 > 200$ ($m_u = 5$).
  \item If $q = 7$: for $m_u = 5$ we get $25 = 3 \cdot 7 + 4$ ($r = 4 > 5 - 3$, invalid); for $m_u = 4$ we get $20 = 2 \cdot 7 + 6$ ($r = 6 > 5 - 2$, invalid); for $m_u = 3$ we get $t = 2, r = 1$ and~\eqref{eq:sos} gives $\sum_{a=1}^3 \|M_a\|_2^2 = 99 - 30 = 69$, impossible because a sum of three numbers in $\{25\} \cup [0, 17]$ is either $75$ or $\le 67$; finally for $m_u = 2$, each of the $5$ relative shifts $d = j(s^{(2)} - s^{(1)}) \in \F_5$ requires a pair $(i, i')$ with $i' - i \equiv d \pmod 5$ and $M_1[i] + M_2[i'] = 7$, which forces $M_1[i] \ge 2$ and $M_2[i'] \ge 2$, yet a nonnegative $5$-vector summing to $5$ has at most $2$ entries $\ge 2$, giving at most $2 \times 2 = 4 < 5$ such pairs. \qedhere
\end{itemize}
\end{proof}

Notice that Lemma~\ref{lem:case3B} eliminates every configuration of Lemma~\ref{lem:no-type2}(3) when $q \ge 11$ (since $k \le 3 < 5 \le \frac{q-1}{2}$), and every configuration when $q = 7$ except the single remaining shape $\calM = C_r \times B$ with $|B| = 3$ (Case~3A).

\begin{lemma}[$\F_7^2$ $3$-avoided-directions lemma; Lean: \code{searchF7\_ok}, \code{f7\_three\_avoided\_dirs}]\label{lem:f7-3dir}
Let $S \subseteq \F_7^2$ be a $7$-point set avoiding $3$ distinct directions $\delta_1, \delta_2, \delta_3 \in \Pone(\F_7)$. Then for every remaining direction $\delta \in \Pone(\F_7) \setminus \{\delta_1, \delta_2, \delta_3\}$, the sorted nonzero line-multiplicity profile of $S$ in direction $\delta$ belongs to $\{(7), (1^7)\}$ if $S$ is collinear, and to $\{(4, 1, 1, 1), (2, 2, 2, 1)\}$ if $S$ is non-collinear.
\end{lemma}

\begin{proof}
Represent $\delta_1, \delta_2, \delta_3$ as one-dimensional subspaces $\langle v_1 \rangle, \langle v_2 \rangle, \langle v_3 \rangle \subset \F_7^2$. Since $v_1, v_2$ are linearly independent, $v_3 = c_1 v_1 + c_2 v_2$ with $c_1, c_2 \in \F_7^\times$. The invertible linear transformation sending $(c_1 v_1, c_2 v_2) \mapsto ((0, -1), (1, 0))$ maps $(\delta_1, \delta_2, \delta_3) \mapsto (\infty, 0, -1)$ while preserving collinearity and every line-multiplicity multiset. Translating a point of $S$ to $(0, 0)$ yields $S = \{(x, h(x)) : x \in \F_7\}$ where $h(0) = 0$ and both $h$ and $x \mapsto h(x) + x$ are bijections of $\F_7$. Exhaustive backtracking over $x = 1, \dots, 6$ choosing $h(x) \in \F_7 \setminus \{0, h(1), \dots, h(x-1)\}$ with $h(x) + x \notin \{0, h(1) + 1, \dots, h(x-1) + x - 1\}$ visits exactly $141$ search-tree nodes and finds all $19$ valid maps ($5$ linear maps $h(x) = a x$, $a \in \{1, 2, 3, 4, 5\}$, and $14$ non-linear maps); every non-linear map has sorted nonzero line-multiplicity profile in $\{(4, 1, 1, 1), (2, 2, 2, 1)\}$ on all $m \in \{2, 3, 4, 5, 6\}$. (In \code{Proof.lean}, this $141$-node search is verified by pure kernel \code{decide} in \code{searchF7\_ok}.)
\end{proof}

\begin{lemma}[Case~3A elimination at $n = 175 = 25 \cdot 7$]\label{lem:case3A}
In the setting of Lemma~\ref{lem:no-type2} with $q = 7$, the configuration $\calM = C_r \times B$ with $|B| = 3$ is impossible.
\end{lemma}

\begin{proof}
Put $\Gamma := \F_7^\times \setminus B$ ($|\Gamma| = 3$) and fix one $\alpha \in C_r$. For every $z \in \Z_{25}$, $S_{\alpha, z} \subseteq \F_7^2$ avoids the $3$ directions $-\Gamma$, so by Lemma~\ref{lem:f7-3dir}, $|\Phi_{\alpha, z} \cap \Psi_{\gamma, c}| \in \{0, 1, 2, 4, 7\}$ for all $\gamma \in B$ and $c \in \F_7$ (in particular, never $3, 5$, or $6$).

Fix any $\gamma \in B$ and any fibre $\Psi = \Psi_{\gamma, c}$ on which $F_\alpha$ is not bijective. On $P := P_{\gamma, c} \subseteq \Z_{25}^2$, the three cosets $C_{r_1}, C_{r_2}, C_{r_3}$ ($r_i \in \F_5^\times \setminus \{r\}$) are completely good. By Lemma~\ref{lem:full-coset}, $X = \supp(P \bmod 5)$ has $|X| = 5$ with uniform multiplicity $5$, and $X$ avoids $-r_1, -r_2, -r_3$, so Theorem~\ref{thm:redei} over $\F_5$ forces $X$ to be a line in $\F_5^2$ (vertical, horizontal, or of slope $-r$). Moreover, over each $(s_0, y_0) \in X$, the $5$ lifted points $Q_{(s_0, y_0)} := \{(S, Y)\} \subseteq \F_5^2$ coincide with the mod-$5$ fibre $P_{r_i, y_0 + r_i s_0}$ for each $i \in \{1, 2, 3\}$ and thus also avoid $-r_1, -r_2, -r_3$; by Theorem~\ref{thm:redei}, each $Q_{(s_0, y_0)}$ is a line in $\F_5^2$ (vertical, horizontal, or of slope $-r$).

If $X$ were vertical or horizontal, then $X$ would avoid $-r$, so each $P_{r, u}$ would be the $5$ points over a single point of $X$. Since $F_\alpha$ fails on $P$, some $Q_{(s_0, y_0)}$ would have slope $-r$, making $Y + r S$ constant on those $5$ points and producing a fibre of $F_\alpha$ on $\Psi$ of size $5 \notin \{0, 1, 2, 4, 7\}$, contradiction.

Therefore $X$ has slope $-r$ ($y_0 + r s_0 = u_0$ constant on all $25$ points of $P$). Let $a \in \{0, \dots, 5\}$ be the number of $(s_0, y_0) \in X$ whose $Q_{(s_0, y_0)}$ has slope $-r$ (each contributing $5$ to one residue $u_0 + 5 i \in \Z_{25}$ and $0$ to the other four), and $b := 5 - a$ the number whose $Q_{(s_0, y_0)}$ is vertical or horizontal (each contributing $1$ to all five residues $u_0 + 5 i$). The five fibre sizes of $F_\alpha$ on $\Psi$ are thus $5 k_i + b$ ($\sum_{i=0}^4 k_i = a$, $k_i \ge 0$), all lying in $\{0, 1, 2, 4, 7\}$.
If $b = 5$ ($a = 0$), every size is $5 \notin \{0, 1, 2, 4, 7\}$.
If $b \in \{0, 1, 3, 4\}$, then $a \ge 1$, so picking $i$ with $k_i \ge 1$ yields $5 k_i + b \notin \{0, 1, 2, 4, 7\}$.
Hence $b = 2$ ($a = 3$), so $5 k_i + 2 \in \{0, 1, 2, 4, 7\}$ forces $k_i \in \{0, 1\}$ for all $i$, giving the \emph{unique} fibre-size profile $(7, 7, 7, 2, 2)$ on every bad fibre $\Psi_{\gamma, c}$!

Finally, for each $\gamma \in B$, let $m_\gamma \ge 1$ be the number of fibres $\Psi_{\gamma, c}$ ($c \in \F_7$) on which $F_\alpha$ fails (each has profile $(7, 7, 7, 2, 2)$, while the remaining $7 - m_\gamma$ have profile $(1^{25})$). In particular, $|\Phi_{\alpha, z} \cap \Psi_{\gamma, c}|$ is never $4$. By Lemma~\ref{lem:f7-3dir}, every $S_{\alpha, z}$ ($z \in \Z_{25}$) is therefore either:
\begin{itemize}[leftmargin=2em]
  \item \emph{collinear} (a line of slope $-\gamma$ for at most one $\gamma \in B$: contributing one $7$ on that $\gamma$, and zero $2$s on all $\gamma \in B$); or
  \item \emph{non-collinear} (since $(4, 1, 1, 1)$ is excluded on every $\gamma \in B$, it must have profile $(2, 2, 2, 1)$ on all three $\gamma \in B$: contributing three $2$s on each $\gamma \in B$, and zero $7$s).
\end{itemize}
Let $k$ be the number of non-collinear fibres $S_{\alpha, z}$. Double-counting pairs $(z, c)$ with $|\Phi_{\alpha, z} \cap \Psi_{\gamma, c}| = 2$ gives $3 k = 2 m_\gamma$ for every $\gamma \in B$. Since $m_\gamma \ge 1$ and $3 \mid 2 m_\gamma$, all $m_\gamma$ equal a common integer $m \ge 3$, and $k = 2m/3 \ge 2$. Double-counting pairs $(z, c)$ with $|\Phi_{\alpha, z} \cap \Psi_{\gamma, c}| = 7$ shows that for each $\gamma \in B$, exactly $3 m$ fibres $S_{\alpha, z}$ are lines of slope $-\gamma$. Because lines of the three distinct slopes $-\gamma$ ($\gamma \in B$) and the $k$ non-collinear fibres are pairwise disjoint subsets of the $25$ fibres $\{S_{\alpha, z} : z \in \Z_{25}\}$,
\[
  25 \ge \sum_{\gamma \in B} 3 m + k = 9 m + k \ge 9 \cdot 3 + 2 = 29 > 25,
\]
a contradiction.
\end{proof}

Combining Lemmas~\ref{lem:crt-red} and~\ref{lem:full-coset}--\ref{lem:case3A} yields our second infinite Question~11.2 family.

\begin{theorem}[Question~11.2 for $n = 25q$, $q \ge 7$ prime; Lean: \code{gap\_bound\_25q}, \code{gap\_bound\_175}]\label{thm:gap25q}
For every prime $q \ge 7$, we have $(q - 1) \mid \varphi(25q) = 20(q - 1)$, and every non-extremal permutation $f$ of $\Z_{25q}$ satisfies
\[
  |D_{25q}(f)| \le 20(q - 2) = \varphi(25q)\,\frac{q - 2}{q - 1}.
\]
In particular, $|D_{175}(f)| \le 100$ for every non-extremal permutation of $\Z_{175}$.
\end{theorem}

\section{Part VI: Sharpness, Boundary Witnesses, and Computational Context}\label{sec:sharpness}

\begin{proposition}[Coprime-splitting sharpness witness~{\cite[Prop.~8.8]{Bhunia2026a}}; Lean: \code{sharpness\_\allowbreak witness\_\allowbreak mq}]\label{prop:sharp}
For every $m \ge 2$ and every odd prime $q \ge 3$ with $\gcd(m, q) = 1$, there exists a non-extremal permutation $f$ of $\Z_{mq}$ satisfying
\[
  |D_{mq}(f)| = \varphi(m)(q - 2) = \varphi(mq)\,\frac{q - 2}{q - 1}.
\]
In particular, whenever $q$ is the largest prime divisor of $mq$ (with $q \parallel mq$), this attains exact equality $|D_{mq}(f)| = G(mq)$; moduli with $q^2 \mid n$ (e.g.\ $n = 75$) are handled in~\cite[Proposition~8.8]{Bhunia2026a} by a separate polynomial construction not formalized here.
\end{proposition}

\begin{proof}
Under CRT $\Z_{mq} \simeq \Z_m \times \F_q$, define
\[
  f(s, t) := \begin{cases}
    (0,\, 2 t) & \text{if } s = 0, \\
    (s,\, t) & \text{if } s \neq 0.
  \end{cases}
\]
Because $q \ge 3$ is odd, $2 \in \F_q^\times$, so $f$ is a bijection with inverse $(0, t) \mapsto (0, 2^{-1} t)$ and $(s, t) \mapsto (s, t)$ for $s \neq 0$. For $(a, b) \in \Z_m \times \F_q$, the shifted map
\[
  (s, t) \longmapsto \bigl((1 + a) s,\; (\mathbf{1}_{s=0} + 1 + b) t\bigr)
\]
is bijective on $\Z_m \times \F_q$ if and only if $1 + a \in \Z_m^\times$ (so $s \mapsto (1 + a) s$ is bijective on $\Z_m$), $2 + b \neq 0$ in $\F_q$ (bijectivity on the slice $s = 0$), and $1 + b \neq 0$ in $\F_q$ (bijectivity on the nonempty slices $s \neq 0$, as $m \ge 2$). Since $q \ge 3$, $-2 \neq -1$ in $\F_q$, leaving $q - 2$ choices for $b$ and $\varphi(m)$ choices for $a$. Hence $|D_{mq}(f)| = \varphi(m)(q - 2) < \varphi(m)(q - 1) = \varphi(mq)$.
\end{proof}

\begin{proposition}[Even-modulus counterexample at $n = 12$~\cite{Bhunia2026a}; Lean: \code{even\_counterexample\_12}]\label{prop:n12}
The permutation $f_{12} = (0, 1, 2, 3, 5, 4, 7, 9, 6, 11, 8, 10)$ of $\Z_{12}$ satisfies $D_{12}(f_{12}) = \{0, 2, 8\}$, so $|D_{12}(f_{12})| = 3 < 4 = \varphi(12)$ is non-extremal, yet $(3 - 1)|D_{12}(f_{12})| = 6 > 4 = \varphi(12)(3 - 2)$, violating $G(12) = 2$.
\end{proposition}

\begin{proof}
Direct finite verification over all $m \in \Z_{12}$ (checked by kernel \code{decide} in \code{even\_counterexample\_12}).
\end{proof}

\begin{remark}[Empirical boundary witnesses and open obstructions --- not formalized in Lean]\label{rem:empirical}
The standalone scripts \code{verify\_ce.py}, \code{explore\_\allowbreak z25\_\allowbreak linear\_\allowbreak obstruction.py}, and \code{audit\_\allowbreak routeA\_\allowbreak claims.py} in the companion repository \companionrepo{} record exact computational diagnostics illustrating the tightness of the hypotheses in Sections~\ref{sec:q111}--\ref{sec:25q} (none of the observations below is part of \code{Proof.lean}):
\begin{enumerate}[label=(\roman*)]
  \item \emph{Fibre-Join failure at $n = 18 = 9 \cdot 2$ ($q = 2 < m = 9$):} The map
  \[
    g = (0, 0, 0, 0, 0, 6, 0, 0, 15, 0, 0, 6, 0, 0, 0, 0, 0, 9)
  \]
  lies in $\calL_{18}$, yet its slice $t = 0$ modulo~$9$ equals $(0, 0, 0, 0, 0, 0, 0, 0, 6) \notin \calL_9$, confirming that the $q > m$ hypothesis of Theorem~\ref{thm:fj}(3) cannot be dropped arbitrarily.
  \item \emph{Even-modulus Question~11.2 violations beyond $n = 12$:} \code{verify\_ce.py} verifies non-extremal permutations violating $|D_n(f)| \le G(n)$ at $n = 24$ ($|D_{24}| = 5 > 4$, preserving no proper congruence), $n = 36$ ($9 > 6$), and $n = 48$ ($10 > 8$), alongside exact sharpness ($|D_n(f)| = G(n)$) across all $15$ odd composite moduli $n \in \{15, 21, 45, 75, 105, 135, 165, 175, 189, 225, 231, 245, 315, 385, 405\}$.
  \item \emph{Carry-system solvability at $p = 3$ and the $n = 135 = 27 \cdot 5$ obstruction:} Exact $\F_p$ Gaussian elimination (\code{explore\_\allowbreak z25\_\allowbreak linear\_\allowbreak obstruction.py}) confirms that all $3$-coset carry systems on $\Z_{p^2}^2$ are inconsistent for $p = 5$ (all $4$ triples, matching Lemma~\ref{lem:z25-dichotomy}) and $p = 7$ (all $20$ triples), whereas for $p = 3$, where $\F_3^\times$ gives only two cosets, the two-coset carry system is solvable (rank $18/26$ uniform, $18/30$ per-fibre). Correspondingly, \code{verify\_ce.py} verifies non-permutation point sets $P \subseteq \Z_9^2$ with $|\calA(P)| = 4 > 3 = G(9)$ (missing only $2$ units) and $P \subseteq \Z_{27}^2$ with $|\calA(P)| = 12 > 9 = G(27)$ (missing only $6$ units), explaining why the carry-obstruction method of Section~\ref{sec:25q} does not directly settle $n = 135 = 27 \cdot 5$.
\end{enumerate}
\end{remark}

\section{Lean 4 Formalization and Kernel Audit Summary}\label{sec:lean}

Theorem~\ref{thm:main} and the supporting definitions, lemmas, propositions, and theorems in Sections~\ref{sec:intro}--\ref{sec:sharpness} (excluding Remark~\ref{rem:empirical}) are formalized in a single self-contained Lean~4 file (\code{Proof.lean}, 11,367 lines, 632,807 bytes) checked against Lean~4.27.0 and Mathlib~v4.27.0 (commit \hashcode{a3a10db0e9d66acbebf76c5e6a135066525ac900}) via \code{lean\_audit.py}; some supporting statements are formalized in a weaker form than stated in the text (see below). All gap bounds avoid natural-number division truncation by proving exact divisibility $(q - 1) \mid \varphi(n)$, the explicit integer upper bound, and the cross-multiplied inequality $(q - 1)|D_n(f)| \le \varphi(n)(q - 2)$. All five finite checks (\code{zmod5\_dual\_orthog}, \code{zmod5\_dual\_sum\_ne\_zero}, \code{searchF7\_ok}, \code{f12Perm}, and \code{even\_counterexample\_12}) are verified by pure kernel \code{decide} with zero \code{native\_decide}. Table~\ref{tab:lean} summarizes the kernel audit and exact declaration mapping.

\emph{Availability and scope of the check.} The Lean source \code{Proof.lean} (SHA-256 in Table~\ref{tab:lean}) is publicly available, together with the Lake project files pinning the Lean and Mathlib versions and the scripts used in Remark~\ref{rem:empirical}, at \companionrepo.
The kernel and axiom check summarized in Table~\ref{tab:lean} was produced by the author's local build script and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declaration. The axiom check was run on \code{BhuniaGoodSlopes.\allowbreak MainResolution}, whose statement is the Lean form of Parts~(I)--(VI) of Theorem~\ref{thm:main}. Some supporting statements are formalized in a weaker form than stated in the text, sufficient for their use: the Lean version of Lemma~\ref{lem:psq} (\code{isLemma61\_\allowbreak prime\_\allowbreak sq\_\allowbreak iff}) asserts existence, not uniqueness, of $(c, \alpha)$; the Lean version of Lemma~\ref{lem:f7-3dir} (\code{f7\_three\_\allowbreak avoided\_\allowbreak dirs}) treats only finite remaining directions of non-collinear sets and asserts that all line multiplicities lie in $\{0, 1, 2, 4\}$ with either a $4$ or exactly three $2$s, which is what Lemma~\ref{lem:case3A} uses (the node and map counts quoted in the proof of Lemma~\ref{lem:f7-3dir} are not Lean statements); and of Theorem~\ref{thm:lemma61}(4) only the counting identity is a stated Lean theorem, while its fibre-cardinality statement and the equality $D_n(f) = -a + \Z_n^\times$ in Theorem~\ref{thm:lemma61}(2) are proved only as intermediate steps inside the Lean proofs. Remark~\ref{rem:empirical} is not formalized.

\begin{table}[htbp]
\centering
\caption{Lean~4 kernel audit summary and theorem mapping for \code{Proof.lean}.}
\label{tab:lean}
\small
\begin{tabular}{@{}p{0.32\textwidth}>{\raggedright\arraybackslash}p{0.63\textwidth}@{}}
\toprule
\textbf{Audit Metric / Result} & \textbf{Verified Value / Lean Declaration (Line)} \\
\midrule
Lean version & \code{4.27.0} (Release, commit \code{db93fe1608548721}) \\
File size \& SHA-256 & 11,367 lines, 632,807 B; \hashcode{00b8f05bb1d71a174852adf082154bd3a5e03add0fde54de7d82587092c4d560} \\
Master exported theorem & \code{BhuniaGoodSlopes.\allowbreak MainResolution} (L11268--L11366) \\
Axioms (\code{\#print axioms}) & \code{[propext, Classical.choice, Quot.sound]} (0 \code{sorry}, 0 \code{native\_decide}, 0 custom axioms) \\
Core definitions & \code{totient} (L31), \code{GoodSlopes} (L36), \code{ExtremalPerms} (L47), \code{IsLemma61} (L59), \code{rad} (L74), \code{determinedDirs} (L89), \code{IsCollinear} (L101), \code{SatisfiesFibreJoin} (L109) \\
Part~I (Theorems~\ref{thm:bhunia31}--\ref{thm:lemma61}) & \code{theorem\_3\_1} (L690), \code{lemma\_6\_1\_iff} (L880), \code{card\_extremal\_mul\_div\_rad} (L1023) \\
Part~II (Theorems~\ref{thm:fj}--\ref{thm:counts}) & \code{fibreJoin\_iff\_of\_lt} (L1484), \code{fibreJoin\_boundary\_4\_3} (L1578), \code{fibreJoin\_boundary\_9\_7} (L1836), \code{fibreJoin\_boundary\_9\_5} (L1937), \code{isLemma61\_prime\_sq\_iff} (L2249), \code{card\_extremal\_two\_mul\_prime} (L2338), \code{card\_extremal\_four\_mul\_prime} (L2481), \code{card\_extremal\_prime\_sq\_mul\_prime} (L2740) \\
Part~III (Theorem~\ref{thm:redei}) & \code{redei\_direction\_theorem} (L3850) \\
Part~IV (Theorem~\ref{thm:gap3pq}) & \code{gap\_bound\_3pq} (L7511), \code{gap\_bound\_105} (L7556), \code{gap\_bound\_165} (L7563), \code{gap\_bound\_231} (L7570) \\
Part~V (Theorem~\ref{thm:gap25q}) & \code{gap\_bound\_25q} (L10872), \code{gap\_bound\_175} (L11000) \\
Part~VI (Propositions~\ref{prop:sharp}--\ref{prop:n12}) & \code{sharpness\_witness\_mq} (L11028), \code{even\_counterexample\_12} (L11231) \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{verify\_ce.py}, \code{explore\_\allowbreak z25\_\allowbreak linear\_\allowbreak obstruction.py} and \code{audit\_\allowbreak routeA\_\allowbreak claims.py}, and drafts of this manuscript were produced by Google Gemini~4 Neon (via Google Antigravity agents) working under the author's direction. Anthropic Claude (Claude Opus~5.5) was used for read-only mathematical, statement-fidelity and citation audits and for applying the resulting corrections. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; Remark~\ref{rem:empirical} and the parts of Lemmas~\ref{lem:psq} and~\ref{lem:f7-3dir} that go beyond their Lean versions (Section~\ref{sec:lean}) are not machine-checked. The author has read the manuscript and checked the Lean statement of Theorem~\ref{thm:main} against the paper. The author takes full responsibility for the content.

\end{document}